\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,microtype}
\usepackage[hidelinks]{hyperref}
\usepackage{xurl}
\hypersetup{pdftitle={Fast Evaluation of Selected-Root Radical Isogenies},pdfauthor={Runsen WANG}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}

\newcommand{\divi}{\operatorname{div}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Tr}{\operatorname{tr}}
\newcommand{\Nm}{\operatorname{Nm}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\softO}{\widetilde O}
\newcommand{\eqc}{\doteq}
\newcommand{\dual}[1]{\widehat{#1}}
\newcommand{\Pplus}{P^+}
\title{Fast Evaluation of Selected-Root Radical Isogenies}
\author{Runsen WANG\thanks{Master's student in Computer Science and Technology.\newline\href{mailto:wangrs2025@shanghaitech.edu.cn}{\texttt{wangrs2025@shanghaitech.edu.cn}}}\\[2pt]
\small School of Information Science and Technology, ShanghaiTech University}
\date{13 December 2026}
\begin{document}
\maketitle
\begin{abstract}
A radical isogeny step must return not only a quotient elliptic curve, but also the particular signed generator of the next kernel specified by a chosen radical. We study the cost of this complete output for a point of order $N\ge4$ in characteristic prime to $2N$. A chord identity permits square-root evaluation of the weighted sums in Decru's all-degree formulas. More generally, a scalar-calibrated translation operator allows descent through any supplied decomposition $N=\prod_i d_i$ without changing the original radical branch. Local invariant derivatives recover the signed point at each quotient. The resulting field-operation bound is $\softO(\log^2 N+\sum_i\sqrt{d_i})$, with root extraction and integer factorization accounted for separately. Over an explicitly represented finite field $\F_q$ containing the root, we combine partial descent with existing efficient isogeny representations to obtain an expected bit bound $(1+\sqrt{\Pplus(\gcd(N,q-1))})(\log q)^{O(1)}$, where $\Pplus(1)=1$. With a supplied signed quotient representation we also recover absolute radical labels, including in even degree, and reduce branch selection to integer factorization and prime-order field logarithms. An ordinary-curve criterion determines when that representation can be constructed by a coprime split of an endomorphism. For ordinary curves with nonexceptional prime-field $j$-invariant and $\ell$ inert in the actual maximal local order, over an explicit power-basis field $\F_{p^d}$ with $p=\ell^{O(1)}$, $d=\ord_\ell(p)$ odd and $\ell^{12/25}\le d\le\sqrt\ell$, we also construct the first descending map and complete selected-root output in expected $\ell^{1+o(1)}d^{-1/3}$ bits. Along families with $d\asymp\sqrt\ell$, this improves the same-output single-block bit exponent from $1$ to $5/6$. We describe the separate conductor obstruction for inert gluings and reuse of a descending map. Recorded same-output timings and synthetic checks are distinguished from the theoretical high-dimensional and extension-field bounds.
\end{abstract}

\section{Introduction}
\label{sec:intro}
Consider an elliptic curve $E$ together with a point $P$ of exact order $N$. After quotienting by $\langle P\rangle$, an isogeny walk needs another marked point if it is to continue without sampling new torsion. A natural requirement on this point $B$ is $\dual\phi(B)=P$, where $\phi:E\to E/\langle P\rangle$ is the quotient. This is not a unique specification: geometrically the fiber has $N$ points. In a radical step the value of a chosen $N$th root specifies one of these points. Changing the root, or returning an arbitrary point in the dual fiber, can therefore change the next step even if the quotient curve is unchanged. In particular, an algorithm for the quotient's $j$-invariant, or for a forward image under $\phi$, does not by itself evaluate a radical step.

Radical isogenies were introduced by Castryck, Decru and Vercauteren~\cite{CDV}. Decru's formulas for all degrees~\cite{DecruAll} establish the correspondence between a radical and the distinguished point, together with formulas for the next Tate parameters. His subsequent work~\cite{DecruModels} improves the direct arithmetic and extends the construction to other models. The purpose here is to accelerate the complete, selected-root computation, not to replace this correspondence or introduce a new choice of radical. Square-root V\'elu~\cite{BDLS} already provides a sublinear algorithm for ordinary quotient computation and forward evaluation; the additional task is to preserve the particular radical and the sign of the dual preimage.

The first observation is that a long product of translated Tate abscissas has a divisor of bounded degree. This permits a direct block evaluation of Decru's five sums. To exploit a decomposition of the degree, however, independent choices of radicals at the successive factors would lose the label of the original step. We instead retain the exact scalar of a translation cocycle. Its subgroup traces carry a marked point and a calibrated scalar through a sequence of normalized quotients. The signed coordinates are obtained from a fixed-order jet, rather than by choosing a square root of an ordinate equation.

\subsection{Input, output, and complexity conventions}
Let $K$ be a field of characteristic zero or of characteristic not dividing $2N$, with $N\ge4$. We work on the smooth Tate model
\begin{equation}\label{eq:tate}
 E=E_{b,c}:\quad y^2+(1-c)xy-by=x^3-bx^2,\qquad P=(0,0),\quad \ord(P)=N.
\end{equation}
A general Weierstrass pair with a point of this order can be put in this form in constant field work. Let $\phi:E\to E'$ be the normalized V\'elu quotient with kernel $\langle P\rangle$. If $\psi_j$ denotes the usual division polynomial ($\psi_2=2y+a_1x+a_3$), the given radical is a specific root $\alpha$ of
\begin{equation}\label{eq:radical}
 \alpha^N=(-1)^{N+1}\frac{\psi_{N-2}(P)}{b\psi_{N-1}(P)}
     =-\frac{1}{b^2\prod_{i=2}^{N-2}x(iP)}.
\end{equation}
Here $\alpha=-\beta$ in the notation of~\cite{DecruAll}. The radicand is nonzero and can be evaluated using a binary division-polynomial recurrence in $O(\log N)$ field operations; the denominator $\psi_2(P)=-b$ is nonzero. The product form is useful for the first algorithm below. We take the exact order of $P$ as an input promise.

The output is the five coefficients of the normalized long Weierstrass curve $E'$, both coordinates of the point $P'_\alpha$ corresponding to $\alpha$ under Decru's bijection, and the next Tate parameters $(b',c')$ and full change of variables. In particular $\dual\phi(P'_\alpha)=P$. We do not require an expanded degree-$N$ rational map. By $[m]$ we denote scalar multiplication, by $[V]$ a point divisor when used in a divisor, and by $\dual f$ the dual of an elliptic isogeny $f$.

For clarity, given a point $B=(r,t)$ of order at least four on a long Weierstrass model with coefficients $a_i$, the Tate conversion is explicitly
\begin{equation}\label{eq:tate-change}
 \begin{gathered}
 s=\frac{3r^2+2a_2r+a_4-a_1t}{2t+a_1r+a_3},\quad
 u=\frac{2t+a_1r+a_3}{r-x(2B)},\\
 b'=\frac{x(2B)-r}{u^2},\qquad c'=1-\frac{a_1+2s}{u},\\
 x=u^2 x_{\rm new}+r,\qquad y=u^3y_{\rm new}+su^2x_{\rm new}+t.
 \end{gathered}
\end{equation}
These are the standard formulas in~\cite[Lemma~2.2]{DecruAll}; the denominators cannot vanish at a point of the stipulated order. Thus the normalized curve and the signed point suffice for the full output.

Field-operation estimates count additions, multiplications, and inversions, and use quasi-linear polynomial arithmetic; $\softO$ suppresses logarithmic factors in the degree. All preprocessing depending on the curve, point, decomposition or root is included. The cost of extracting or choosing the root itself is separate. If the root is in an extension, field operations after extraction are over $K(\alpha)$ (or an explicitly specified containing field). Factoring $N$ is not a field operation, nor is it assumed free when a decomposition is not supplied. In the finite-field results $q$ always denotes the cardinality of the \emph{actual working field}, not necessarily that of the original curve. A field presentation is supplied; construction of a field containing an as-yet-unextracted root is not charged to the selected-root algorithm.

\subsection{Results and their distinct hypotheses}
The principal result, proved in Sections~\ref{sec:blocks}--\ref{sec:cost}, is as follows.
\begin{theorem}[Factored selected-root evaluation]\label{thm:main}
With the input above and any known decomposition $N=\prod_{i=1}^s d_i$ with $d_i\ge2$, the complete output is computable in
\[
 \softO\!\left(\log^2N+\sum_{i=1}^s\sqrt{d_i}\right)
\]
field operations, with no new root choices. With one block $d_1=N$ the bound is $\softO(\sqrt N)$ and needs no integer factorization. For a fixed bound on the prime factors of $N$, a balanced schedule gives $O_B(\log N\log\log N)$ field operations when those factors are supplied.
\end{theorem}
For example, two known comparable factors give $\softO(N^{1/4})$. For unrestricted prime degree, the general field-operation bound remains softly square-root; a different bit-complexity improvement for a special inert family is given in Section~\ref{sec:inert-first-descent}.

\begin{theorem}[Finite-field reduction]\label{thm:finite}
Suppose the input and selected root lie in an explicit field $k=\F_q$ of odd characteristic prime to $N$. Put $G=\gcd(N,q-1)$ and $R=\Pplus(G)$, with $\Pplus(1)=1$. The complete output is computable in expected
\[
 (1+\sqrt R)(\log q)^{O(1)}
\]
bit operations. This includes point counting, integer preprocessing and the construction of the required efficient isogeny representations. Moreover $NG\mid\#E(k)$, so $R\le G\le\sqrt q+1$ and the bound is uniformly $q^{1/4}(\log q)^{O(1)}$.
\end{theorem}
This is a reduction using existing high-dimensional isogeny algorithms, not an implementation of them. It is polynomial in $\log q$ when $G=1$. In Section~\ref{sec:represented} we consider the separate setting in which an efficient signed representation of the quotient is already supplied. Absolute labels can then be evaluated in expected polynomial time, and selecting a point from a given radical additionally requires factoring $G$ and prime-order multiplicative logarithms for primes dividing $G$. Section~\ref{sec:ordinary} gives an ordinary-curve test under which the cost of finding that representation is also covered. These results have characteristic $p>3$ and are not unrestricted curve-input algorithms for prime degrees with $N\mid q-1$. Appendix~\ref{app:inert} describes the obstruction and an equivalence for auxiliary inert gluings.\par

Finally, Theorem~\ref{thm:first-inert} in Section~\ref{sec:inert-first-descent} starts directly from the marked input at an inert prime. On ordinary curves with nonexceptional prime-field $j$-invariant and the explicit extension-degree and local-order promises stated there, the first map and the full selected-root output are constructed in expected $\ell^{1+o(1)}d^{-1/3}$ bits, versus $d\ell^{1/2+o(1)}$ bits for the single-block baseline. There is no supplied descending map, known CM basis or rational division-point assumption. In contrast to Theorem~\ref{thm:finite}, the large extension degree requires explicit accounting of the bit costs of conversion and label selection. This result is restricted to the stated family and does not establish a general sub-square-root field-operation bound.

\section{Direct square-root evaluation of the radical formulas}
\label{sec:blocks}
We first give a construction directly in terms of Decru's formulas, which also explains the native timing comparison in Section~\ref{sec:experiments}. Write $a_1=1-c$, $a_3=-b$, $x_i=x(iP)$, and
\[
 U_1=1,\qquad U_i=\prod_{k=2}^i x_k,\qquad h_i=\alpha^i U_i\quad(1\le i\le N-2).
\]
All $x_i$ in the products are nonzero: the points with abscissa zero are precisely $P$ and $-P$. For $e=(e_0,\ldots,e_r)$ from
\[
 \mathcal E=\{(1),(2),(1,1),(2,1),(1,1,1)\}
\]
put $M_e=\sum_{i=1}^{N-2-r}\prod_{t=0}^r h_{i+t}^{e_t}$, with empty sums zero. By~\cite[Theorem~3.1 and Proposition~3.2]{DecruAll}, the five quantities, $h_{N-2}$, and the input determine the full output by constant work. More explicitly, their inputs to the direct formulas are
\begin{align*}
 S_1&=bM_{(1)},& S_{1,1}&=b^2M_{(2)},\\
 S_2&=(b/\alpha)M_{(1,1)}-b h_{N-2},&
 S_{1,2}&=(b^2/\alpha)M_{(2,1)},\\
 S_3&=\alpha^{-3}M_{(1,1,1)}-\alpha^{-2}h_{N-2}^2-\alpha^{-1}h_{N-2}.
\end{align*}
The change coefficients and next Tate model follow from equations (8)--(9) of~\cite{DecruAll}; applying the inverse Tate conversion recovers the normalized long quotient. In particular the selected point is $(r,t)$ on that quotient. We accelerate these scalar sums without changing any of their values.

\begin{lemma}[A product as a chord quotient]\label{lem:chord}
Let $F_0=1$ and $F_j(Z)=\prod_{t=1}^j x(Z+tP)$. In the baby range $1\le j\le \lfloor\sqrt N\rfloor+1$ for $N\ge64$, let $y-s_jx-b=0$ be the chord through $-P,-jP$, using the tangent if $j=1$. Then
\begin{equation}\label{eq:chord}
 F_j(x,y)=b U_j\frac{y+(a_1+s_j)x}{x(x-x_j)}.
\end{equation}
This is an equality of rational functions, not an assertion that the displayed denominator is nonzero everywhere.
\end{lemma}
\begin{proof}
Since $\divi(x)=[P]+[-P]-2[O]$, the translated sum of divisors telescopes to
\[
 \divi(F_j)=[O]+[-(j+1)P]-[-P]-[-jP].
\]
The nonvertical chord $L_j=y-s_jx-b$ meets $E$ at $-P,-jP,(j+1)P$, with multiplicities. Thus $F_j=C_j(x-x_{j+1})/L_j$. Evaluate at $P$ to get $C_j=bU_j$ (neither factor is zero there). Negation sends $y$ to $-y-a_1x-a_3$, and
\[
 L_j(Z)L_j(-Z)=-x(x-x_j)(x-x_{j+1}).
\]
The identity follows by restricting the line norm to the equation of $E$, or comparing its cubic leading coefficient and roots. Cancelling as rational functions gives~\eqref{eq:chord}.
\end{proof}
For $N<64$ direct summation is sufficient. Otherwise put $m=\lfloor\sqrt N\rfloor$ and take full blocks with heads $d=2m,3m,\ldots$ satisfying $d+m+1\le N-2$. The omitted prefix and suffix have $O(m)$ entries. Precompute the first $2m+1$ multiples of $P$, the chord data through $m+1$, and the giant points $dP$ by steps of $mP$. The giant heads avoid $\pm P$ and $\pm jP$ for $j\le m+1$. Formula~\eqref{eq:chord} can therefore be evaluated there without singular denominators, even when a head is a point of order two. The anchors $U_d$ are obtained from $U_{2m}$ by the rule $U_{d+m}=U_dF_m(dP)$, with a direct traversal of the final suffix. This even computes the radicand in $O(m+N/m)$ field operations if desired. Given $\alpha$, consecutive powers of $\alpha^m$ supply the $h_d$.

For each $e$, set $w=\sum_t e_t$ and construct once the function
\begin{equation}\label{eq:moments}
 A_e(Z)=\sum_{j=0}^{m-1}\prod_{t=0}^r\bigl(\alpha^{j+t}F_{j+t}(Z)\bigr)^{e_t}.
\end{equation}
At the head $dP$, the block contributes $h_d^w A_e(dP)$ to $M_e$. Indeed $h_{d+j+t}=h_d\alpha^{j+t}F_{j+t}(dP)$. The block convention permits the last triple summand to read two positions beyond its block. Assigning by starting index and summing the remaining prefix and suffix with their pattern-specific endpoints counts every summand exactly once.

Each summand of~\eqref{eq:moments} is represented by $(A(x)+yB(x))/D(x)$ with bounded polynomial degrees; use the Weierstrass equation to reduce higher powers of $y$. Combine triples by a balanced addition tree,
\[
 (A,B,D)\oplus(U,V,W)=(AW+UD,\ BW+VD,\ DW).
\]
Degrees at a node with $k$ leaves are $O(k)$ even without polynomial cancellation. With quasi-linear polynomial multiplication, the tree costs $\softO(m)$, and subproduct/remainder trees evaluate its three polynomials at all $x(dP)$ in $\softO(m+N/m)$. Repeated abscissas cause no problem. Substitute the corresponding ordinate, divide by the nonzero denominator and multiply by the anchor. The native implementation factors the common powers of $x$ from the denominator and shares overlapping factors between consecutive baby intervals, without changing~\eqref{eq:moments}. Together with the boundary work this proves the direct $\softO(\sqrt N)$ complete-output bound.

\section{A calibrated trace and the selected branch}
\label{sec:trace}
The five moment sums are useful for a single step, but do not immediately explain how to split the degree without replacing the chosen root. The following formulation makes the scalar being transported explicit.

Let $D=[O]-[-P]$, $\tau(Z)=Z+P$, and on rational functions put
\begin{equation}\label{eq:operator}
 a(Z)=\alpha x(Z+P),\qquad T(f)=a\,\tau^*f,\qquad A_j=T^j(1).
\end{equation}
We have $\divi(a)=D-\tau^*D$. The product of the $N$ translates of $x$ is a constant, because its divisor vanishes. For the local parameter $z=-x/y$ at $O$, the terms at $O,P,-P$ have leading terms $z^{-2},-bz,bz$, respectively; hence that constant is $-b^2U_{N-2}$. Equation~\eqref{eq:radical} implies $T^N=\id$. In particular
\begin{equation}\label{eq:powers}
 \divi(A_j)=D-(\tau^j)^*D,\qquad
 A_{i+j}=A_i\,(A_j\circ\tau^i).
\end{equation}
The scalar is part of $A_j$: retaining only its divisor would not suffice.

\begin{lemma}[Identification with Decru's chosen root]\label{lem:branch}
With $H_N=\sum_{j=0}^{N-1}A_j$ and $D'=[O']-[-P'_\alpha]$,
\begin{equation}\label{eq:fulltrace}
 H_N(O)=1,\qquad \divi(H_N)=D-\phi^*D'.
\end{equation}
\end{lemma}
\begin{proof}
First work over $\C$ with the uniformization in~\cite[Section~3]{DecruAll}. Write $E=\C/\Lambda$, $P=z_0\bmod\Lambda$, and $E'=\C/\Lambda'$ with $\Lambda'=\Lambda+\Z z_0$. Use Decru's scale $\kappa_0$ so that the input Tate abscissa is $\kappa_0^2(\wp_\Lambda(z)-\wp_\Lambda(z_0))$. Put $K_\Lambda(z,z_0)=\sigma(z+z_0)/(\sigma(z)\sigma(z_0))$. The sigma addition identity gives
\[
 x(z+z_0)=-\frac{\kappa_0^2}{\sigma(z_0)^2}
             \frac{K_\Lambda(z+z_0,z_0)}{K_\Lambda(z,z_0)}.
\]
Since $\alpha=-\beta$, $a$ is this ratio of Kronecker functions multiplied by $\epsilon=\beta\kappa_0^2/\sigma(z_0)^2$, precisely the scalar of~\cite[Lemma~3.9]{DecruAll}. Thus $H_N$ is the twisted Kronecker sum divided by $K_\Lambda(z,z_0)$. Proposition~3.11 of that paper identifies the numerator with $e^{-T_0z}K_{\Lambda'}(z,w_0)$, where $w_0$ is the point labelled by $\beta$ and $T_0$ is its quasi-period correction. The exponential is nonvanishing. The ratio therefore has the divisor in~\eqref{eq:fulltrace}; its value at $O$ is one by the common residue at zero. This calculation fixes the label and its sign, not just the dual relation.

For specialization use the smooth marked-curve base $Y_1(N)$ over $\Z[1/(2N)]$ and the finite \'etale root cover of~\cite[Section~3.4]{DecruAll}. The Tate coefficients and the nonzero radical are regular there. Each nonidentity summand in $H_N$ is regular at the origin with zero value, by~\eqref{eq:powers}; the trace is consequently nonzero on every fiber. The divisor argument of Lemma~\ref{lem:subgroup} below and the jet readout of Lemma~\ref{lem:readout} define the marked point by regular functions on this cover, using only its unit constant term at the origin and the normalized quotient. The characteristic-zero identity therefore extends: the cover is smooth over the localized integers and its complex points are dense in the required algebraic sense. It agrees with Decru's regular branch section. This also establishes the formula in small odd characteristic, without invoking analytic functions there.
\end{proof}

\subsection{Subgroup descent}
At an intermediate curve $C$ maintain a translation point $S$ of order $n$, a negative mark $U\ne O$, and an exact rational multiplier $a$. With $D_C=[O]-[U]$ require
\begin{equation}\label{eq:inv}
 \divi(a)=D_C-\tau_S^*D_C,\qquad (a\tau_S^*)^n=\id.
\end{equation}
Initially $(S,U)=(P,-P)$. Let $d\mid n$, $k=n/d$, $V=[k]S$, and $\pi:C\to C_1$ be the normalized quotient by $\langle V\rangle$. Put
\begin{equation}\label{eq:subtrace}
 Q_d=\sum_{j=0}^{d-1}T^{kj}(1),\qquad T=a\tau_S^*.
\end{equation}
\begin{lemma}[Descent of a marked divisor]\label{lem:subgroup}
At every stage reached from the initial input, there is a rational point $U_1$ such that, for $D_1=[O_1]-[U_1]$,
\begin{equation}\label{eq:descent-div}
 Q_d(O)=1,\quad T^k Q_d=Q_d,\quad
 \divi(Q_d)=D_C-\pi^*D_1,\quad \dual\pi(U_1)=U.
\end{equation}
If $n>d$, the unique descended multiplier $a_1$ satisfies
\begin{equation}\label{eq:descendmult}
 \pi^*a_1=a\frac{Q_d\circ\tau_S}{Q_d},\qquad
 T_1=a_1\tau_{\pi(S)}^*,\qquad T_1^k=\id.
\end{equation}
\end{lemma}
\begin{proof}
For $j\ne0$, the divisor of $T^{kj}(1)$ is $[O]+[U-jV]-[U]-[-jV]$. In particular it vanishes at $O$. The identity summand is one there. The operator $T^k$ cyclically permutes the summands, proving invariance. Consider
\[
 Z_d=\divi(Q_d)-D_C+\pi^*[O_1].
\]
This is effective: each possible pole away from $U$ is simple at a nonzero kernel point, and at $U$ at most one extra simple pole is allowed. At $O$ the trace is a unit. If $U$ is in the kernel, the pole at $U$ may be double (there is just one summand with both poles there), which is exactly the allowance in this divisor. This handles the full initial block as well. The divisor has degree $d$ and is invariant under translation by $V$: indeed the equation $T^kQ_d=Q_d$ gives invariance of $\divi(Q_d)-D_C$. The kernel acts freely on geometric points, so the effective divisor consists of one orbit, with multiplicity one. It is $\pi^*[U_1]$. Invariance under the ground-field Galois action, or descent of divisors along the finite \'etale quotient, gives a rational point $U_1$. Taking classes in $\operatorname{Pic}^0$ gives the dual equation. The mark is nonzero by this equation.

For the multiplier, write $A_k=T^k(1)$. The cocycle gives $A_k\,(a\circ\tau_{kS})=a\,(A_k\circ\tau_S)$. Combine with $Q_d\circ\tau_{kS}=Q_d/A_k$ to see that the right side of~\eqref{eq:descendmult} is kernel-invariant. Its divisor is the pullback of $D_1-\tau_{\pi(S)}^*D_1$. The exact intertwining identity
\begin{equation}\label{eq:intertwine}
 T(Q_d\pi^*f)=Q_d\pi^*(T_1f)
\end{equation}
shows $T_1^k=\id$, using $T^kQ_d=Q_d$ and the fact that $k\pi(S)=O_1$.
\end{proof}
At a quotient $\psi:E\to C$ of cumulative degree $A$, let $M=-U$ and $N=An$. The identities
\begin{equation}\label{eq:order}
 \dual\psi(M)=P,\qquad [A]M=\psi(P)=S
\end{equation}
follow by induction from~\eqref{eq:descent-div} and the defining identities of duals. Hence $[N]M=O$ and $M$ has exact order $N$. After any proper nontrivial quotient, the mark is therefore outside the smaller remaining kernel. Initially $U=-P$ is outside every proper subgroup. These facts justify all uses of the descent state, including for even layers.

The full trace factors exactly, not just up to scalar:
\begin{equation}\label{eq:tracefactor}
 \sum_{j=0}^{n-1}T^j(1)=Q_d\,\pi^*\left(\sum_{i=0}^{k-1}T_1^i(1)\right).
\end{equation}
To see this, sum~\eqref{eq:intertwine} over $i$ after applying $T^i$ to the subgroup sum. Induction proves that the final divisor is the one in~\eqref{eq:fulltrace}, independently of the order of supplied factors. It follows that the final positive mark is $P'_\alpha$. There are no intermediate radical extractions.

\subsection{The scalar passed to the next curve}
For $S\ne O$ and $U\ne O,S$, a representative of $D_C-\tau_S^*D_C$ is the reciprocal chord ratio
\begin{equation}\label{eq:generalchord}
 R_{U,S}(Z)=\frac{x(Z)-x(S-U)}{L_{U,-S}(Z)},
\end{equation}
where $L_{U,-S}$ is the nonvertical line through $U$ and $-S$ with coefficient one on $y$. If $U=-S$ use the tangent; if $U=S$ use $1/(x-x(U))$, whose divisor is $2[O]-[U]-[-U]$. For a zero translation use the constant representative. Thus every cocycle power is stored in bounded degree with its own scalar. For a nonvertical representative, its leading term at $O$ is $-z$; write the leading term of $a$ as $-\kappa z$. Initially $\kappa=b\alpha$.

At a proper layer $Q_d(S)$ is finite and nonzero. The point $S$ is outside the subgroup and is not $U$, so it is not a possible pole. By~\eqref{eq:descent-div} a zero there would require $\pi(S)=U_1$, impossible by the exact order~\eqref{eq:order}. The normalized quotient preserves the first-order local parameter, and~\eqref{eq:descendmult} therefore gives
\begin{equation}\label{eq:kappa}
 \kappa_1=\kappa Q_d(S).
\end{equation}
Since the new translation and mark have the known orders, their multiplier has a simple zero at $O_1$ and its divisor and leading coefficient determine it uniquely. Equation~\eqref{eq:kappa} is the scalar calibration carrying the original root to the next layer.

\section{Reading the signed point from a jet}
\label{sec:jets}
Let $\delta$ be the derivation dual to the invariant differential $dx/(2y+a_1x+a_3)$; write $v=\delta x=2y+a_1x+a_3$. On a normalized quotient $\pi:C\to C_1$ the coefficients $a_1,a_2,a_3$ are retained. Denote the corresponding functions on $C_1$ by $x_1,v_1$.
\begin{lemma}[Signed jet readout]\label{lem:readout}
If $Q(O)=1$ and $\divi(Q)=D_A-\pi^*D_B$ with $D_A=[O]-[-A]$ and $D_B=[O_1]-[-B]$, for nonzero points $A,B$, then for $L=\delta Q/Q$,
\begin{equation}\label{eq:readout}
 x_1(B)=x(A)-(\delta L)(O),\qquad
 v_1(B)=v(A)-(\delta^2 L)(O).
\end{equation}
In particular these values give the signed ordinate by $y_1(B)=(v_1(B)-a_1x_1(B)-a_3)/2$.
\end{lemma}
\begin{proof}
For a principal divisor $\divi(f)=\sum_W n_W[W]$, the rational-function identity
\begin{equation}\label{eq:logderiv}
 \delta\left(\frac{\delta f}{f}\right)(Z)=-\sum_W n_W x(Z-W)
\end{equation}
holds in every odd characteristic. One verification is to use generators of principal divisors on an elliptic curve: chords, tangents and vertical lines, and their quotients. The identity is additive under multiplication. For a vertical line it follows by substituting the addition law; for a chord it is the identity for its three intersection points, with the pole of order three at $O$. Equivalently, over characteristic zero it is the second logarithmic derivative of the product of translated sigma functions, with $x=\wp+\text{constant}$ in invariant coordinates. This verifies the chord and vertical-line identities over the generic Weierstrass curve. Clearing denominators gives polynomial identities in the Weierstrass and point coordinates over $\Z[1/2]$ (the chord can be written through two generic points and extended to tangents by the doubling formula). They specialize to the same rational-function identities on smooth curves, including characteristic three. Principal divisors are generated by these relations: replace a sum of two point divisors by their sum in the group law and an origin divisor using a chord divided by a vertical line. This proves~\eqref{eq:logderiv} without dividing by three.

Apply~\eqref{eq:logderiv} to the indicated divisor. V\'elu's abscissa formula, with the sum over $W\in\ker\pi$, gives
\[
 \delta L(Z)=x(Z+A)-x_1(\pi Z+B)+x_1(\pi Z)-x(Z).
\]
The regular correction $x_1\circ\pi-x$ has constant term zero at $O$. Its invariant derivative there is $\sum_{W\in\ker\pi\setminus\{O\}}v(W)=0$, because opposite points cancel and order-two points contribute zero. Evaluating the identity and its derivative at $O$ proves~\eqref{eq:readout}. The differential is preserved by normalization. As $Q$ is a unit at $O$, three local invariant derivatives suffice; these are computed from formal coefficients through degree three, not by division by $3!$.
\end{proof}
Apply the lemma at each stage with $A=-U$ and $B=-U_1$. This is why the scalar descent determines a signed point without any extra square-root choice. In characteristic three the invariant derivation is still calculated by applying it to the truncated local series (or using Hasse coefficients); no ordinary Taylor factorial inverse is used.

\section{Cost of the calibrated algorithm}
\label{sec:cost}
The preceding construction describes which function must be evaluated; we now give the sublinear evaluation, including its input-dependent preparation. The layer input consists of the curve, $S,U,n$ and the exact multiplier, with a supplied divisor $d\mid n$. Put $V=[n/d]S$ and $B_j=T^{jn/d}(1)$. The pair consisting of a translation and its multiplier is composed by~\eqref{eq:powers}. To compose two bounded-degree representatives, translate the second one, multiply, and replace the product by the representative~\eqref{eq:generalchord} for the sum of the translations. Its scalar can be read by comparing leading Laurent coefficients at $O$. All the functions involved have bounded degrees, so this costs a bounded number of field operations even if a factor has a zero or pole there. The vertical and identity cases use their own leading coefficients. Binary powering therefore prepares the translation by $V$ with its exact multiplier in $O(\log n)$ field operations.

\subsection{Baby and giant traces}
Let $m=\lfloor\sqrt d\rfloor$ and $s=\lfloor d/m\rfloor$. Generate the baby powers $B_j$ by successive composition, and build
\[
 W_m(Z)=\sum_{j=0}^{m-1}B_j(Z)=\frac{F(x)+yG_0(x)}{C_0(x)}.
\]
The bounded-degree chord representatives, rationalizing a line denominator by its conjugate and cancelling its third intersection abscissa as in Lemma~\ref{lem:chord}, have denominators supported at $x(U)$ and $x(jV)$. In the vertical case only one abscissa occurs. Thus the balanced denominator tree used in Section~\ref{sec:blocks} produces polynomials of degree $O(m)$ in $\softO(m)$ work. Compute giant translations and calibrated multipliers $B_{rm}$ by successive composition with $B_m$. The exact block identity is
\begin{equation}\label{eq:traceblocks}
 Q_d(Z)=\sum_{r=0}^{s-1}B_{rm}(Z)W_m(Z+[rm]V)
          +\sum_{j=sm}^{d-1}B_j(Z).
\end{equation}
We need a jet at $O$ to order three and, in a proper descent, the value at $S$. For the noninitial full blocks, evaluate $F,G_0,C_0$ and a bounded number of their Hasse derivatives at the corresponding abscissas. Polynomial multipoint evaluation takes $\softO(m+d/m)$ field operations. Translated local coordinates at each regular point are obtained by a bounded-order expansion of the group law; an ordinary local parameter at a point of order two need not be its abscissa. The known ordinate and its expansion suffice to evaluate the numerator. Since $B_{rm}(O)=0$ for $r>0$, the second-order expansion of the translated baby sum already suffices for the third-order jet of each such block.

There is a small but important denominator issue. The noninitial full heads satisfy $m\le rm\le d-m$, so they avoid $\pm[j]V$ for $1\le j<m$. For the shifted column at $S$, the entire coset is disjoint from the kernel. At most two distinct centers in each column can have abscissa $x(U)$. Evaluate those exceptional blocks directly, as well as the initial block and the tail. For each such block, generate its $O(m)$ powers and use their reduced representatives and bounded-order local expansions. If individual factors in the product form of~\eqref{eq:traceblocks} have a removable singularity, compute the original powers instead of dividing by a zero denominator. All summands at $O$ are regular; in the column at $S$ the possible poles are absent by the order argument in Section~\ref{sec:trace}. Thus the total exceptional work is $O(m)$. Small $d$ may simply use termwise evaluation. Repeated abscissas at regular heads do not affect multipoint evaluation. This proves the layer trace bound $\softO(m+d/m)$, including the calibration value~\eqref{eq:kappa}.

\subsection{Quotient and forward images}
The usual quotient work can be included at the same asymptotic cost. The existing square-root organization of V\'elu sums~\cite{BDLS} gives the quotient and forward evaluation. Here is also a block argument for the particular sums needed in a layer. Write the usual Weierstrass invariants as $b_2,b_4,b_6$. For $W\ne O$ define
\[
 t_W^*=6x(W)^2+b_2x(W)+b_4,\quad
 u_W^*=4x(W)^3+b_2x(W)^2+2b_4x(W)+b_6.
\]
Summing over the whole nonzero kernel, put
\[
 t_*=\tfrac12\sum_W t_W^*,\qquad
 w_*=\tfrac12\sum_W(u_W^*+x(W)t_W^*).
\]
These are V\'elu's coefficient sums: opposite points have equal contributions; at a point of order two $u_W^*=0$ and $t_W^*/2$ is the single-point contribution. The new coefficients are $a_4-5t_*$ and $a_6-b_2t_*-7w_*$, with $a_1,a_2,a_3$ unchanged. To sum any of these fixed-degree polynomials in $x(W)$, build a baby sum of its translates by $jV$ and evaluate at giant heads, exactly as for rational functions above but without multipliers. Each translated term has bounded degree, with denominators supported at the corresponding baby abscissa. Handle the block containing $O$ directly, omitting $O$, and the short tail directly. The same argument for the translates of $x,y$ gives
\[
 x_1(\pi S)=x(S)+\sum_{W\ne O}(x(S+W)-x(W)),
\]
with the analogous formula for $y_1$, if $S$ is outside the subgroup. If $S$ lies in the kernel the image is $O_1$. Thus both the normalized coefficients and the needed forward image cost $\softO(\sqrt d)$, in any of the characteristics under consideration. This is a use of square-root quotient arithmetic, not a claim that ordinary quotient acceleration is new.

\subsection{Total cost and scheduling}
For the $i$th layer let $n_i=N/(d_1\cdots d_{i-1})$. Preparing the subgroup costs $O(\log n_i)$, and the trace, quotient, signed readout and scalar update cost $\softO(\sqrt{d_i})$. Including the radicand and final conversion, the field count is
\begin{equation}\label{eq:costtotal}
 O\!\left(\log N+\sum_i\log n_i\right)+\sum_i\softO(\sqrt{d_i}).
\end{equation}
There are at most $\log_2N$ layers. This proves the first assertion of Theorem~\ref{thm:main}. One may stop after a known partial factorization and use one block for the remaining degree. Even composite blocks may, but need not, be refined into powers of two and an odd part by exact division. For a balanced semiprime of known factors, the two square roots sum to $O(N^{1/4})$. No assertion is made here that factoring an arbitrary integer $N$ has this cost.

For a fixed bound $B$ on the prime factors, it is possible to avoid repeated powering at each of $s=O(\log N)$ small layers. Arrange the ordered factors in a binary tree balanced by number of leaves. At a node of degree $n=LR$, first prepare the subgroup translation operator $T^R$ of order $L$ by binary powering. Recursively descend through this left half, carrying the parent translation point and its multiplier scalar as auxiliary data, before descending through the right half with the resulting operator of order $R$. More precisely, the parent trace for the left half is a product of the pulled-back leaf traces by~\eqref{eq:tracefactor}. Its evaluation at the parent translation is obtained by evaluating each leaf trace at the successive forward images of that point. At a proper descendant of that parent it is outside the leaf kernel, and its image after the leaf cannot equal the full-order mark. The same proof of~\eqref{eq:kappa} thus applies when updating the parent scalar. Transporting auxiliary translations costs one forward image and one trace value per pending ancestor per leaf. At a leaf of bounded degree this costs $O_B(1)$ per ancestor; at most $O(\log s)$ are pending. At each depth of the tree, the sum of the binary powering logarithms is $O(\log N)$, because the degrees of the disjoint factor intervals multiply to at most $N$. The total cost is $O_B(\log N\log\log N)$ (with the bounded small orders understood separately). This schedule preserves exactly the same traces and branch as the sequential one.

\section{A finite-field reduction without factoring the residual degree}
\label{sec:finite}
The preceding results are field-operation bounds. We now use a different kind of algorithm: represent and manipulate isogenies without writing their dense rational maps. Throughout this section the actual field is $k=\F_q$ of odd characteristic $p$, with $p\nmid N$. Integer and field arithmetic of size polynomial in $\log q$, Schoof point counting~\cite{Schoof}, and efficient representation conversion, dual computation and coprime splitting of elliptic isogenies as in Robert~\cite[Corollary~5.22 and Propositions~6.4, 6.11]{RobertHD} are charged. The representation includes degrees and signed evaluation on polynomial-degree extensions, and can be converted using small CRT torsion bases. Its cost is not that of a dense map or a table on $E(k)$. We use expected polynomial time to allow randomized field algorithms and padding. No general high-dimensional implementation is assumed in our experiments.

\begin{lemma}[A unique rational inverse of a residual dual]\label{lem:residual}
Let $C/k$ have a rational point $S$ of exact order $B>1$ with $\gcd(B,p(q-1))=1$. Given $C,S,B$, one can compute a representation of the normalized quotient $\phi_B:C\to D$ by $\langle S\rangle$, and evaluate the unique inverse of $\dual\phi_B$ on $C(k)$, in expected polynomial bit complexity in $\log q$. The degree $B$ need not be factored.
\end{lemma}
\begin{proof}
Let $K_0=\#C(k)$, $h=K_0/B$, $t=q+1-K_0$, and let $\pi_q$ be Frobenius. Since $2-t\equiv1-q\pmod B$, choose
\[
 k_0\equiv(1-h)(2-t)^{-1}\pmod B,\qquad m_0=1+Bk_0.
\]
Take $m=m_0+jB^2$ for $j=0,1,2$, choosing a candidate with
\begin{equation}\label{eq:accept}
 m\not\equiv0,t\pmod p.
\end{equation}
Since $p\nmid B$ and $p$ is odd, the three residues of $m$ modulo $p$ are distinct and at most two are forbidden. This avoids any need for an invertibility test on the whole rational group.

The directly evaluable endomorphism $\gamma=[m]-\pi_q$ has degree
\begin{align*}
 \deg\gamma&=m^2-tm+q=BH,\\
 H&=h+(2-t)u+Bu^2\equiv1\pmod B,\qquad u=(m-1)/B.
\end{align*}
It is separable of degree prime to $p$ by~\eqref{eq:accept}. It kills $S$ since $m\equiv1\pmod B$. As $\gcd(B,H)=1$, the subgroup killed by $B$ in its kernel has order exactly $B$ and is $\langle S\rangle$. Coprime splitting gives $\gamma=\chi\phi_B$ with $\deg\chi=H$. All integers here have $O(\log q)$ bits.

As $m\equiv1\pmod B$ and $\gcd(B,q-1)=1$, choose integers $r_B,s_B$ by B\'ezout such that $r_B(m-q)+s_B B=1$. For $M\in C(k)$, put
\[
 R_M=[r_B]\dual\chi(M)+[s_B]\phi_B(M).
\]
Both terms are points on $D$. Using $\dual\phi_B\dual\chi=\dual\gamma=[m]-\dual\pi_q$ and $\dual\phi_B\phi_B=[B]$, we obtain
\[
 \dual\phi_B(R_M)=[r_B(m-q)+s_BB]M=M,
\]
because $\dual\pi_q$ acts as $[q]$ on rational points. The dual kernel is Cartier dual to the constant cyclic kernel, and is isomorphic as a group scheme to $\mu_B$. Its rational points are trivial, giving uniqueness. Normalizing the intermediate model, with the accompanying change on $\chi$, gives the required V\'elu quotient. Point counting, the bounded choice of shift, representation construction, splitting and dual evaluation are all expected polynomial-time operations in $\log q$; neither $H$ nor $K_0$ is factored. The B\'ezout expression also applies when $m-q$ is not a unit modulo $K_0$.
\end{proof}

\paragraph{Normalization including characteristic three.}
For completeness, if a computed factor is on a different Weierstrass model, complete the square on both curves (only division by two is used). With $Y=y+(a_1x+a_3)/2$ on the source and $X_0,Y_0$ on the target, its pullbacks at the source origin have expansions
\[
 X_0\circ f=c_0x+d_0+O(z^2),\qquad Y_0\circ f=\lambda Y+O(z^{-1}),\qquad
 \lambda^2=c_0^3\ne0.
\]
Postcompose with $X=(X_0-d_0)/c_0$, $Y'=Y_0/\lambda$, then undo completion of the square using the source long coefficients. The map now has the normalized differential and the abscissa correction vanishes at $O$. The normalized V\'elu map is uniquely characterized by these conditions and the given kernel, including the abscissa translation that is not removed by differential normalization alone in characteristic three. The signed companion is changed by the inverse isomorphism. The required fixed Laurent coefficients can be read by finite-algebra evaluation after representation conversion~\cite[Section~6]{RobertHD}.

\begin{proof}[Proof of Theorem~\ref{thm:finite}]
Let $A$ contain the full prime powers in $N$ of the primes dividing $q-1$, and $B=N/A$. Thus $\gcd(A,B)=1$ and $\gcd(B,q-1)=1$. Calibrated descent through the prime factors of $A$ produces a normalized quotient $\psi:E\to C$ of degree $A$, the translation $S=\psi(P)$ of order $B$, and the positive mark $M$ of order $N$ with $\dual\psi(M)=P$ and $[A]M=S$. If $A=1$ take $C=E$, $S=M=P$. If $B>1$, use Lemma~\ref{lem:residual} on $S$ and compute the unique rational inverse of the residual dual at $M$. The remaining calibrated trace would produce a rational point in this fiber, so uniqueness identifies the result with the original branch. If $B=1$ the descent is complete. The final Tate conversion is constant field work.

It suffices to factor $G=\gcd(N,q-1)$, not $N$. Its prime support yields $A$ by exact division. Bounded prime-divisor search (Bostan--Gaudry--Schost~\cite[Lemma~13]{BGS}), with doubling cutoffs and removal of found factors, finds this support in $(1+\sqrt R)(\log N)^{O(1)}$ bit operations, where $R=\Pplus(G)$. A residual prime can be recognized by primality testing; for a composite residual its least prime factor is at most $R$. Each prime layer of $A$ costs at most $\sqrt R$ up to logarithmic factors, and there are at most $\log_2N$ such layers. Explicit finite-field operations cost $(\log q)^{O(1)}$ bits, and $N\le(\sqrt q+1)^2$. The residual lemma and the integer operations give the stated expected bound.

Finally, the cyclic group generated by the selected rational point of order $N$ meets $\ker\dual\phi(k)$ trivially: its restriction under $\dual\phi$ is injective. The rational dual kernel has order $G$. Their product is a subgroup of $E'(k)$, so $NG\mid\#E'(k)=\#E(k)$. Since $G\mid N$, Hasse's bound yields $G\le\sqrt q+1$. At trace zero, $N\mid q+1$ and hence $G\mid2$, so the bound is polynomial in $\log q$ for every rational-root input.
\end{proof}

The shifted Frobenius is important here. For example, over $\F_{29}$, take $(b,c)=(8,13)$ and $N=6$, so the rational group has order 36 and trace $-6$. There are two rational labels, 4 and 25 in the $\alpha$ convention. The split is $A=2,B=3$. The intermediate and final normalized long coefficients are $(17,21,21,23,0)$ and $(17,21,21,0,21)$ (in the order $a_1,a_2,a_3,a_4,a_6$), and $S=(24,5)$. The unshifted $1-\pi_q$ has degree 36, with complementary degree 12 not prime to 3. The choice $m=16$ instead gives degree $381=3\cdot127$. One can use $r_B=-1,s_B=-4$, since $(-1)(16-29)+(-4)3=1$. Other admissible shifts, such as $m=7$ or $25$, do not make $m-q$ invertible modulo 36, but the same B\'ezout inverse works. The two branches are as follows:
\begin{center}
\begin{tabular}{rcc}
\toprule
$\alpha$& Intermediate positive mark & Final selected point\\
\midrule
4 & $(14,23)$ & $(17,14)$\\
25 & $(18,0)$ & $(28,23)$\\
\bottomrule
\end{tabular}
\end{center}
The small exact-map checker verifies both partial and residual dual identities. The example illustrates why a unique residual rational inverse can preserve a branch even when there are several original rational roots.

\section{Absolute radical labels from a represented quotient}
\label{sec:represented}
We turn to the case in which the quotient itself is already available in an efficient signed representation. Even a fast quotient map does not directly specify the radical label of one of its dual preimages. A comparison with an arbitrary rational lift, without a consistent scalar normalization, can lose information, especially in even degree.

In this section $k=\F_q$ is explicit, $p=\operatorname{char}k>3$, $p\nmid N$, and $P$ is as before. The representation of $\phi$ includes its degree, target, and signed evaluations on polynomial-degree extensions of $k$, as in~\cite{RobertHD}. It is understood that the map is the normalized quotient or is normalized at polynomial cost. The time to obtain this input is excluded here and considered separately in Sections~\ref{sec:ordinary} and~\ref{sec:inert-first-descent}.
\begin{theorem}[Labels and selection with a given map]\label{thm:represented}
Given the represented quotient and a point $B\in E'(k)$ satisfying $\dual\phi B=P$, one can compute its absolute radical label $\alpha_B$ in expected polynomial time in $\log q$ and the representation size and evaluation costs. This is valid for even as well as odd $N$ and requires no field logarithm or initially chosen radical.

Given instead a valid selected root $\alpha\in k$, the complete selected-root output can be computed with the additional costs of factoring $G=\gcd(N,q-1)$ and polynomially many prime-order multiplicative logarithms in $k$ for primes $\ell\mid G$. No full rational torsion hypothesis is needed. For a polynomial-size efficient representation and $q=p$ or $p^2$, the resulting expected bit complexity, including integer factorization and field-logarithm preprocessing, is unconditionally
\[
 \exp\!\left(O\!\left(\sqrt{\log q\log\log q}\right)\right).
\]
\end{theorem}

\subsection{The ratio to be evaluated}
Write $D_T=[O]-[-T]$ on either curve, and let $\eqc$ denote equality up to one nonzero constant. Given a dual lift $B$, the divisor $D_P-\phi^*D_B$ is principal by duality. Let $h=h_{\phi,B}$ be a function with that divisor. Lemma~\ref{lem:branch}, together with the full-trace invariance $TH_N=H_N$, proves
\begin{equation}\label{eq:label}
 \alpha_B=\frac{h(Z)}{h(Z+P)x_{\rm Tate}(Z+P)}.
\end{equation}
In particular, this is an \emph{absolute} label in the convention~\eqref{eq:radical}. The formula uses the input Tate abscissa, even if a different model is employed for isogeny evaluation. Arbitrary choices of an overall constant for $h$ cancel, but independently changing scalars at the two evaluations is not permitted.

\subsection{Recovering an exact ratio from a fourth power}
Suppose for the moment that we can evaluate $J\eqc h^4$ with one common scalar. Taking a translation ratio of $J$ alone would only give a fourth power of the label and need not distinguish even-degree branches. A duplication identity removes this ambiguity. Use short models in characteristic $p>3$, and for $T\ne O$ put
\begin{equation}\label{eq:L4}
 L_{2,T}(W)=\frac{2y(W)}{x(W)-x(W+T)},\qquad
 L_{4,T}(W)=L_{2,T}(W)^2L_{2,T}([2]W).
\end{equation}
For $T=O$ put both functions equal to one. The divisor of $y$ is $[2]^*[O]-4[O]$; the denominator in $L_{2,T}$ has double poles at $O,-T$ and four simple zeros at $[2]W=-T$. For the latter assertion, equality of abscissas implies opposite points unless $T=O$; the solutions are not points of order two. Simplicity follows from the invariant derivative of the abscissa difference, which is twice $2y(W)$ there and nonzero. Hence
\[
 \divi(L_{m,T})=[m]^*D_T-mD_T\qquad(m=2,4),
\]
where the second case follows from the first by composition. Since multiplication commutes with $\phi$,
\begin{equation}\label{eq:Ffour}
 F(W)=J(W)\frac{L_{4,P}(W)}{L_{4,B}(\phi W)}\eqc h([4]W).
\end{equation}
Choose any $D_4$ with $[4]D_4=P$. At regular arguments, (\ref{eq:label}) becomes
\begin{equation}\label{eq:exactlabel}
 \boxed{\displaystyle \alpha_B=
 \frac{F(W)}{F(W+D_4)x_{\rm Tate}([4](W+D_4))}.}
\end{equation}
The two unknown constants agree, and the result is independent of $D_4$. When $N$ is odd take $D_4=[4^{-1}\bmod N]P$; otherwise factor the constant-degree equations for the finite \'etale fiber of $[4]$, of size 16, to find a point over an extension of degree at most 16. This does not require a rational $N$-division point of $P$. The same construction can evaluate ratios of $h$ at other generic arguments using fourth preimages. Its purpose is to recover the sign and all other root information, even when $4\mid N$.

\subsection{A common-scalar evaluator by homogeneous lifting}
We describe the construction of $J$. This is the place where the efficient representation is essential; the quotient's $j$-invariant or a table of its values on rational points is insufficient.

Choose a squarefree integer $b_0>N$ by multiplying successive primes greater than 16 not dividing $pN$, stopping at the first crossing. These divisibility tests do not require factoring $N$. The prime number theorem, and the $O(\log q)$ total logarithmic weight of excluded prime divisors, give a largest auxiliary prime $O(\log(3q))$ and $b_0=O(N\log(3q))$. Use a four-square matrix $A$ with $A^t A=AA^t=(b_0-N)1_4$; the four squares can be found in expected polynomial time by~\cite{PT}. On $X=E^4\times(E')^4$ the map
\begin{equation}\label{eq:matrix}
 \Phi=\begin{pmatrix}A&-\dual\phi\,1_4\\ \phi\,1_4&A^t\end{pmatrix},
 \qquad \Phi^\dagger\Phi=\Phi\Phi^\dagger=[b_0]
\end{equation}
has multiplier $b_0$ for the product principal polarization, where $\dagger$ denotes polarized adjoint. This is the padding construction underlying Robert's representation theorems~\cite[Theorem~5.19 and Corollary~5.22]{RobertHD}. We use its factorization into steps of the small auxiliary prime multipliers and level-four theta embeddings. The terminal embedding is the product embedding, with the terminal map fixed by the signed matrix~\eqref{eq:matrix}.

Let $\iota$ insert an elliptic point in the first $E$ slot. Put $B$ in the first $E'$ slot of a vector $Y$ and zero elsewhere, and set
\[
 V=[b_0^{-1}\bmod N]\Phi^\dagger Y,\qquad v=[b_0^{-1}\bmod N]P.
\]
Then $\Phi V=Y$, and $v$ is the first $E$ coordinate of $V$. This uses $[N]B=\phi P=O$. Take product linear sections $s_0,s_1$ of the level-four product embedding, with divisor $4[O]$ on the first $E$ and first $E'$ factor respectively. On other factors choose sections nonzero at the constant restrictions that occur (on varying factors the same section occurs in both evaluations). If $\widetilde\Phi$ is a homogeneous tuple of degree $b_0$ inducing the map, put
\begin{equation}\label{eq:J}
 Q_0(\mathbf x)=\frac{s_1(\widetilde\Phi(\mathbf x))}{s_0(\mathbf x)^{b_0}},\qquad
 J(W)=f_{b_0,-v}(W)^4\frac{Q_0(\iota W+V)}{Q_0(\iota W)}.
\end{equation}
Here $\mathbf x$ is any homogeneous representative and $f_{b_0,-v}$ is a Miller function with divisor $b_0[-v]-[-P]-(b_0-1)[O]$. It can be evaluated by a binary chain. The $Q_0$ ratio has divisor $4(b_0 D_v-\phi^*D_B)$: in the source denominator only the translated first $E$ coordinate contributes a nonconstant ratio, and in the target numerator only the first $E'$ coordinate changes under the translation by $Y$. Combining divisors proves $J\eqc h^4$ with a single constant. Evaluation uses the homogeneous tuple rather than independently rescaled point images.

For precision about this distinction, we explain how to recover a homogeneous circuit using the projective evaluators in the representation model. This argument is an additional scalar-calibration step, not a new construction of the high-dimensional isogeny chain.

\paragraph{Recovering a homogeneous tuple at one small step.}
Let the step have multiplier $r\mid b_0$ and dimension $g\le8$. Write $\mathcal L=4\Theta$ for the line bundle of the complete level-four embedding (we use additive notation for line bundles). Its pullback from the next variety is $\mathcal L^{\otimes r}$: the equality holds for polarization classes and any discrepancy of symmetric principal representatives is two-torsion, removed by the fourth power. The standard normal-generation theorem for ample line bundles to powers at least three on abelian varieties gives the needed generation of $H^0(\mathcal L^{\otimes j})$ by degree-$j$ monomials (in particular for $j=r,2r$). The step therefore has a genuine basepoint-free homogeneous tuple of degree $r$ in the input coordinates.

Evaluate projective images of independent samples pushed through the prefix of the chain. Impose the linear cross-product equations requiring a candidate tuple to agree with the projective image at each sample, taking for the terminal step the actual product images under~\eqref{eq:matrix}. Certify that the degree-$2r$ monomial evaluations on the sample set have rank $D=(8r)^g=\dim H^0(\mathcal L^{\otimes 2r})$ by Riemann--Roch. Choose a solution nonzero on a sample. Its cross-products with a genuine tuple then vanish identically as sections of $\mathcal L^{\otimes 2r}$. Locally dividing by a nonvanishing genuine coordinate identifies the candidate with a scalar times the genuine tuple; these local quotients glue to a global regular function on the projective variety. It is a constant, and is nonzero. Consequently this procedure does not introduce point-dependent scalars.

Monomial enumeration need not be exponential in $r$. At each degree keep a basis of evaluated monomial columns, multiply the retained monomials by each of the (bounded number of) degree-one coordinates, and prune again. Any relation discarded on the samples remains a relation there after multiplication. Keep actual monomials as basis representatives for the circuit. At degree $j$ at most $(4j)^g$ columns survive. At rank $D$ in degree $2r$, agreement on all these samples certifies the claimed global identities; in degree $r$ the pruned basis also spans all sections. For $4D$ samples dense elimination up to degree $2r$ has polynomial cost (for fixed $g$, $O_g(r^{3g+1})$ field operations suffices).

For the rank test, if the prefix has multiplier $a$, pullback of a nonzero degree-$2r$ section is a nonzero section of degree $8ra$ on each of the original elliptic factors. On an independent uniform product sample, its zero probability is at most $8gra$ divided by the smallest rational elliptic group size; this follows by induction on factors using the divisor degree on each factor. Since $ra\le b_0$, a bounded relative extension of the sampling field makes this at most $1/2$ by Hasse's bound. Until rank $D$ is attained, there is some nonzero section vanishing on all current samples; the next sample increases rank with probability at least $1/2$. Expected sample count is at most $2D$; restart after $4D$ to obtain bounded expected trials. Compose the recovered homogeneous tuples without expanding the degree-$b_0$ composition.

\paragraph{Field and preprocessing costs.}
The initial level structure requires bounded-degree torsion, and the prime steps are odd. Conversion to the small-prime chain is charged, as are its level models and signed evaluations. The primes are $O(\log q)$ and their elliptic torsion fields have degrees at most $|\operatorname{GL}_2(\F_r)|<r^4$; the CRT construction works with separate fields and polynomial-degree composita, not the entire $b_0$-torsion in a single field. This is the efficient representation framework of~\cite[Section~5]{RobertHD}. The common sampling field can be enlarged by bounded relative degree for the rank test above. We only need polynomial-degree fields for construction; the bounded-degree fourth-division claim concerns the final label computation, not every intermediate representation field. The excluded argument sets in~\eqref{eq:L4}--\eqref{eq:J}, including the logarithmically many Miller charts, have $O(b_0+N+\log b_0)$ geometric points by pullback degrees. Generic evaluations at the two offsets in~\eqref{eq:exactlabel} therefore have bounded expected rejection cost over a sufficiently large bounded-degree extension of the field of the circuit. All computation is polynomial in $\log q$ and the representation costs. The computed label belongs to $k$ because the divisor and the dual lift are rational and the root-to-point bijection is Galois-equivariant. This proves the first part of Theorem~\ref{thm:represented}.

\subsection{Finding the rational dual fiber}
The given valid root ensures the existence of a rational lift. The rational dual kernel is cyclic of order $G$. We need a lift $B_0$ and a generator $U_0$ of that rational kernel, without assuming that a full basis of $N$-torsion is rational. Point counts and efficient dual and exact map division are supplied by the algorithms in~\cite[Propositions~6.4 and 6.6]{RobertHD}.

Write $N=AC$ where $A$ contains the full prime powers of primes in $G$, so $\gcd(C,q-1)=\gcd(A,C)=1$. This split can be found by repeated gcd and exact division. For each coprime component $m$ let $P_m$ be the CRT projection of $P$, so the projected points sum to $P$.

\paragraph{The component prime to $q-1$.}
If $C>1$, form the integral map
\[
 J_C=\frac{\phi(1-\dual\pi_q)}{[C]}.
\]
Indeed if $\rho$ is the quotient by $\langle P_C\rangle$, then $1-\pi_q=f\rho$ and $\phi=\sigma\rho$, so $J_C=\sigma\dual f$. The exact division algorithm does not require the prior construction of $\rho$. Now $\dual\phi J_C=[A](1-\dual\pi_q)$, so
\[
 B_C=[(A(1-q))^{-1}\bmod C]J_C(P_C)
\]
is a rational lift of $P_C$. This is polynomial time with no factorization of $C$.

\paragraph{Membership and logarithms in rational primary groups.}
For a prime $\ell\mid G$, on either elliptic curve $L/k$ use the nondegenerate reduced Tate pairing
\[
 L(k)/\ell L(k)\ \times\ L(k)[\ell]\longrightarrow\mu_\ell(k).
\]
See~\cite[Theorem~3.26 and Remark~3.27]{RobertPair}. Against a fixed point $X$ of order $\ell$, a uniform first argument gives a nontrivial value with probability $1-1/\ell$. Pairing a second candidate $Y\in L(k)[\ell]$ with the same argument and solving an order-$\ell$ field logarithm yields the only possible digit $j$ for $Y=[j]X$. Verify this point equality: a pairing value alone does not certify membership in the line. Use Miller evaluation with moved divisors and avoid its finitely many exceptional charts. For small fields direct tables suffice. For $X$ of order $\ell^a$ and $Y$ killed by $\ell^a$, recover membership and a logarithm by successive digits: starting with $t=0$, at digit $i$ solve
\[
 [\ell^{a-1-i}](Y-[t]X)=[j]\,[\ell^{a-1}]X,
 \qquad t\gets t+j\ell^i.
\]
Reject if the left side is not killed by $\ell$ or if the point equality fails. This needs only prime-order field logarithms, not $\mu_{\ell^a}(k)$.

\paragraph{Constructing the remaining lift components.}
Factor $G$. For $m=\ell^a\parallel A$, put $w=\min(a,v_\ell(q-1))$. Geometrically $\dual\phi$ maps $E'[m]$ onto $\langle P_m\rangle$; its kernel there is of order $m$. The promised rational lift of $P$ splits the rational restriction, and the rational kernel has order $\ell^w$. Consequently
\[
 E'(k)[m]\simeq\Z/m\Z\oplus\Z/\ell^w\Z.
\]
To obtain generators, multiply uniform rational points by the prime-to-$\ell$ cofactor of the group order to sample the full Sylow subgroup. For two sampled generators $X,Y$ of orders $\ell^u\ge\ell^v$, test whether $[\ell^{v-1}]Y=[j\ell^{u-1}]X$. If so, replace $Y$ by $Y-[j\ell^{u-v}]X$ and repeat, decreasing its order; restart if it vanishes. Independent top order-$\ell$ points certify a direct sum, as any nontrivial intersection contains an order-$\ell$ point. Check that the product of orders equals the known Sylow order, otherwise restart. A uniform pair generates a rank-two finite abelian $\ell$-group with probability $(1-\ell^{-1})(1-\ell^{-2})$, seen by reduction modulo $\ell$. This gives bounded expected trials.

Truncate the resulting cyclic factors to exponent at most $m$ by multiplying their generators by the appropriate powers of $\ell$. Write their dual images as $[s]P_m,[t]P_m$ using the digit test; surjectivity guarantees one coefficient, say $s$, is a unit modulo $m$. Set $B_m=[s^{-1}\bmod m]X$ and $U_m=Y-[t]B_m$. The first point maps to $P_m$, and the second generates the rational kernel of the restriction, since these points still generate the truncated group. Summing $B_C$ and the $B_m$ gives a lift $B_0$ of $P$; summing the $U_m$ gives a generator $U_0$ of order $G$.

If $G=1$ return $B_0$. Otherwise label $B_0$ and $B_0+U_0$ by~\eqref{eq:exactlabel}, and define
\begin{equation}\label{eq:select}
 \zeta=\frac{\alpha_{B_0+U_0}}{\alpha_{B_0}},\qquad
 \zeta^i=\frac{\alpha}{\alpha_{B_0}},\qquad P'_\alpha=B_0+[i]U_0.
\end{equation}
To justify the exponent equation, for any kernel point $U$ use the principal divisor $D_{B+U}-D_B-D_U$ on the target. The ratio $h_{\phi,B+U}/h_{\phi,B}$ equals, up to a constant, $h_{\phi,U}$ times a pulled-back function. Here $\divi(h_{\phi,U})=-\phi^*D_U$, which is principal because $\dual\phi U=O$. Translation by $P$ cancels the pullback, so by~\eqref{eq:label} the change of label depends only on $U$, and is multiplicative in $U$. The root-to-point bijection implies that this character is injective, so $\zeta$ has exact order $G$. Equation~\eqref{eq:select} is solved by CRT and prime-power digits in the multiplicative group. Finally use~\eqref{eq:tate-change}.

There are polynomially many prime-order logarithms, including all the membership checks. For arbitrary $q$ leave their costs and the cost of factoring $G$ explicit. For $q=p$ or $p^2$ use the rigorously analyzed Pomerance and Lovorn algorithms (as recorded in~\cite[Section~3.12]{HAC}), with Lenstra--Pomerance integer factorization~\cite{LP}. If full-field logarithms are used, a primitive generator can be found with factorization of $q-1$ within the same bound, and subgroup equations reduce to linear congruences modulo $q-1$. No conjectural smoothness or matrix-rank assumption is needed for this $\exp(O(\sqrt{\log q\log\log q}))$ estimate. This concludes the proof of Theorem~\ref{thm:represented}.

\section{When the represented quotient can be constructed from an ordinary curve}
\label{sec:ordinary}
We now remove the supplied-map hypothesis on a specified class of ordinary inputs. The criterion concerns the actual endomorphism order rather than only the discriminant of the endomorphism field. In particular, it includes cases in which Frobenius has a repeated eigenvalue on the marked torsion and the input point has no rational division point. It does not solve arbitrary descending or ascending quotients. Section~\ref{sec:inert-first-descent} gives a separate construction for some genuinely descending inputs.

Continue to assume $p>3$. Let $M$ be the odd part of $N$, $M=AC$ with $A$ the full odd primary part supported on $G=\gcd(N,q-1)$ and $C$ the prime-to-$(q-1)$ part. If $M=1$ a normalized degree-two chain directly supplies the representation. For $M>1$ put $t=q+1-\#E(k)$ and
\begin{equation}\label{eq:primitive}
 z_0=\prod_{\ell\mid A}\ell^{b_\ell},\quad
 b_\ell=\max\{j:(2\pi_q-[t])/[\ell^j]\in\End(E)\},\quad
 \delta_0=\frac{2\pi_q-[t]}{[z_0]},\quad D_0=\frac{4q-t^2}{z_0^2}.
\end{equation}
Thus $\delta_0^2=[-D_0]$ and $\Tr(\delta_0)=0$. Exact endomorphism division and its test are available by~\cite[Proposition~6.6 and Example~6.7]{RobertHD}. Test each power from the original expression; its norm bounds the search. Division by the product follows by B\'ezout. Only the primes of $A$ (obtained from factoring $G$) are needed, not a factorization of the rest of the discriminant. For each odd $\ell\mid A$, $\delta_0$ is a primitive generator of the trace-zero part of $\End(E)\otimes\Z_\ell$. Indeed, the trace splits off the scalars at an odd prime, and its kernel has rank one; primitivity follows from maximality of $b_\ell$. In particular $1,\delta_0$ generate the actual local order, even when it is nonmaximal.

\begin{theorem}[Ordinary marked-input criterion]\label{thm:ordinary}
For each $\ell^e\parallel A$, test for an eigenvalue $\lambda_\ell\bmod\ell^e$ by the membership procedure of Section~\ref{sec:represented}, and require
\begin{equation}\label{eq:test}
 \delta_0 P_{\ell^e}=[\lambda_\ell]P_{\ell^e},\qquad
 \ell\nmid\lambda_\ell\quad\text{or}\quad v_\ell(D_0+\lambda_\ell^2)=e.
\end{equation}
There is no test on $C$. Acceptance is equivalent to both of the following:
\begin{enumerate}
 \item There exists an ordinary endomorphism $\gamma$ killing $P_M$ with $\deg\gamma=MH$, $\gcd(H,pM)=1$.
 \item The odd quotient by $\langle P_M\rangle$ preserves the endomorphism order, identified by transport in the rational endomorphism algebra.
\end{enumerate}
On acceptance the complete selected-root computation from the curve, including a signed representation of the quotient, has the expected polynomial overhead, integer-factorization and prime-order logarithm costs of Theorem~\ref{thm:represented}. In particular, for $q=p$ or $p^2$ it has expected bit complexity $\exp(O(\sqrt{\log q\log\log q}))$, including map construction. If $q=N^{O(1)}$ this is $N^{o(1)}$.
\end{theorem}
\begin{proof}
First suppose $\gamma$ as in (1) exists. At $\ell^e\parallel A$, its $\ell$-primary kernel is exactly the marked subgroup, so every ordinary endomorphism, commuting with $\gamma$, preserves that subgroup. In the local order write $\gamma=x+y\delta_0$ with $x,y\in\Z_\ell$. If $\delta_0$ acts on the subgroup by $\lambda_\ell$, then $x=-y\lambda_\ell+c\ell^e$ and its norm equals
\[
 y^2(D_0+\lambda_\ell^2)-2cy\lambda_\ell\ell^e+c^2\ell^{2e}.
\]
The eigenvalue equation implies $D_0+\lambda_\ell^2\equiv0\pmod{\ell^e}$. If the second test failed, the displayed norm would be divisible by $\ell^{e+1}$, contrary to (1). For a nonunit eigenvalue the norm test is independent of the choice of integer lift of $\lambda_\ell$, since the difference of its squares upon adding $\ell^e$ times an integer is divisible by $\ell^{e+1}$.

Conversely suppose the tests pass. On the $C$ part set $\lambda_C=(2-t)z_0^{-1}\bmod C$; it is the action of $\delta_0$ on $P_C$ and a unit since $2-t\equiv1-q\pmod C$. Combine it with the local eigenvalues to form $\lambda\bmod M$. In particular $M\mid D_0+\lambda^2$. For an integer $a$ put $m=\lambda+aM$ and
\begin{equation}\label{eq:ordinaryshift}
 \gamma=\delta_0-[m],\qquad H=\frac{D_0+m^2}{M}=\frac{D_0+\lambda^2}{M}+2\lambda a+Ma^2.
\end{equation}
Choose $a$ by CRT to make $H\equiv1\pmod C$ and $H\equiv1\pmod\ell$ at the other unit eigenvalues. At every nonunit eigenvalue the test already forces $H$ to be a unit. Adding $0,M,2M$ to $a$ gives three choices to avoid the at most two forbidden roots modulo $p$. This yields (1) with $O(\log q)$-bit integers. The exact degree and kernel specify the coprime split $\gamma=\chi\phi_M$, $\deg\phi_M=M$; Robert's splitting algorithm supplies its represented factors.

Condition (1) also implies (2). Away from the primes of $M$, the isogeny $\phi_M$ induces equality of local orders (its inverse in the localized isogeny category is its dual divided by its degree). At primes of $M$, the same holds for the companion $\chi$ because its degree $H$ is a unit there. Conjugation by their composition is trivial in the commutative rational endomorphism algebra. Thus the orders are locally equal everywhere.

Finally, suppose (2) holds. Then $\delta_0$ descends through the odd quotient, so the marked subgroup is stable. At a prime $\ell^e\parallel A$, use a Tate-module basis with first vector lifting $P_{\ell^e}$. In the source lattice and the enlarged lattice of the quotient, its matrices have the respective forms
\[
 \begin{pmatrix}a&u\\ \ell^e c&-a\end{pmatrix},\qquad
 \begin{pmatrix}a&\ell^e u\\ c&-a\end{pmatrix},\qquad a\equiv\lambda_\ell\pmod{\ell^e}.
\]
If the norm test failed, $\ell\mid a$ and $\ell^{e+1}\mid a^2+D_0=-\ell^e cu$. Primitivity at the source forces $u$ to be a unit, since an endomorphism killing the full $\ell$-torsion is divisible by $[\ell]$. Thus $\ell\mid c$. The second matrix now vanishes modulo $\ell$, which contradicts primitivity in the equal target order. This proves the equivalence.

To finish the algorithm, normalize the signed odd quotient on short models by the differential: if its pullback scalar is $v$, postcompose by $(x,y)\mapsto(v^2x,v^3y)$. A short isomorphism with differential one is the identity in characteristic $p>3$, including at curves with extra automorphisms. The scalar is available from evaluation over dual numbers after HD conversion. Push the remaining two-power kernel forward and take normalized degree-two steps. The resulting map has the original cyclic kernel; returning to the input long-coordinate convention gives the normalized V\'elu map. Apply Theorem~\ref{thm:represented}. The only nonpolynomial costs are the stated factorization and prime-order logarithms; the exact division and splitting do not factor $C$ or $H$.
\end{proof}

The endpoint criterion is horizontality of the odd quotient, not a condition that every conceivable decomposition of it be horizontal. Polynomial-time horizontal evaluation is already established by Robert and Page--Robert~\cite{RobertHD,Clapotis}; the point here is the local test from the actual order, the explicit coprime shift without factoring its cofactor, and its integration with the exact selected-root output.

\subsection{Prime-degree and composite examples}
When $N=\ell\ge5$ is prime and $E[\ell]$ is rational, put $A_1=(\pi_q-1)/[\ell]$. A marked line admits rational roots exactly when $A_1$ preserves it. Indeed, a rational lift of $P$ and the rational dual kernel together give full rational $\ell$-torsion on the quotient. This is equivalent to integrality of $(\pi'_q-1)/[\ell]$, which is equivalent to descent of $A_1$ through the marked quotient. If in addition $v_\ell(4q-t^2)\in\{2,3\}$, then $b_\ell=1$ in~\eqref{eq:primitive}; stability follows from the preceding criterion, and the norm of the primitive trace-zero element has valuation at most one. The test therefore passes for every valid rational-root input of that prime degree on the curve.

The following families illustrate the scope and the failure cases. They are existence constructions, not claims of fast generation of the curves. For each prime $\ell\ge5$ take the least prime $p$ in the indicated reduced progression, so $p=\ell^{O(1)}$ by Linnik's theorem~\cite{Linnik}. The chosen nonzero trace is less than $\sqrt p$; the trace and norm of the specified element $A_*$ are integral, its order contains Frobenius, and the ordinary isogeny class contains a curve with that endomorphism order by Waterhouse~\cite[Theorems~4.1, 4.2]{Waterhouse}.

\paragraph{Split case, without a rational division point.}
Take $p\equiv1\pmod{\ell^8}$, $t=2+\ell^2$, and $\End(E)=\Z[A_*]$ for $A_*=(\pi_p-1)/[\ell]$. The order discriminant $(t^2-4p)/\ell^2$ is 4 modulo $\ell$, so precisely two lines are stable, and both pass~\eqref{eq:test}. Full $\ell$-torsion is rational and $v_\ell(\#E(\F_p))=2$, precluding rational $\ell$-division of a generator. These are prime-degree cases with $G=N$ for which the ordinary construction applies. The least possible norm of a noninteger element of this order is at least one quarter the absolute order discriminant; the argument does not require a small endomorphism.

\paragraph{Nonmaximal order and a nonunit eigenvalue.}
Take $p\equiv1\pmod{\ell^{16}}$, $t=2+\ell^7$, $A_*=(\pi_p-1)/[\ell^2]$, and $N=\ell^2$. Here $\delta_0=2A_*-[\ell^5]$ is primitive, with $v_\ell(D_0)=3$. In a basis $e,\delta_0 e$ of the rational $N$-torsion (choose it first modulo $\ell$, where $\delta_0$ is nonzero nilpotent), the stable cyclic lines of order $N$ have generators $P=\delta_0 e+[\lambda]e$, with $\lambda\in\ell\Z/\ell^2\Z$. Indeed a primitive eigenvector has unit coefficient on $\delta_0 e$ and $\lambda^2=-D_0\bmod N$. All these kernels are stable under $A_*$; the quotient still has full rational $N$-torsion, so all labels are rational. For $\lambda\ne0$ the norm test has valuation two and passes, although $[N]T=P$ implies $\pi_p T-T=A_*P=[\lambda/2]P\ne O$. The case $\lambda=0$ fails the norm test despite stability and rationality of all roots.

\paragraph{Inert obstruction.}
Take $a=1+\ell$ and a positive nonsquare $u\bmod\ell$ smaller than $\ell$. Set $p\equiv a^2\pmod{\ell^{12}}$, $t=2a+u\ell^4$, $A_*=(\pi_p-[a])/[\ell^2]$, and $N=\ell$. Then the order discriminant is $4u\bmod\ell$, nonsquare. The primitive trace-zero element has no eigenline, yet $A_1=1+[\ell]A_*$ preserves every line. Thus all lines admit rational labels and none is isolated by the coprime ordinary endomorphism split. Again $v_\ell(\#E(\F_p))=2$ and no generator has a rational $\ell$-division point. This obstructs that splitting method, not the supplied-map algorithm. Appendix~\ref{app:inert} gives a more general structural obstruction to certain auxiliary gluings at such an inert prime. The following section treats a different, explicit extension-field family in which the first descent can be accelerated without the coprime ordinary splitting criterion.

\section{Fast first descent at inert primes over extension fields}
\label{sec:inert-first-descent}

The preceding criterion cannot isolate an order-$\ell$ cyclic subgroup by a coprime split of an ordinary endomorphism when $\ell$ is inert in the maximal local order. The gluing reductions of Appendix~\ref{app:inert} allow an existing descending map to be reused but do not supply the initial map at reduced cost. We now give a different construction that starts with the marked curve itself. Its advantage is specific to an explicit extension-field bit model: the kernel is rational as a subgroup over the prime field, whereas its generator requires a relatively large extension. Combining contributions of small scalar multiples \emph{before} evaluating in that extension reduces the cost of constructing the first quotient and obtaining signed interpolation data. The radical selects the branch in the subsequent computation.

\subsection{The input family and the bit bound}
\begin{theorem}[Selected-root evaluation at inert primes]\label{thm:first-inert}
Let $\ell\ge5$ and $p>3$ be distinct primes, with $p\le\ell^{C_0}$ for a fixed constant $C_0$. Suppose
\begin{equation}\label{eq:inert-drange}
 d=\ord_\ell(p),\qquad d\text{ odd},\qquad
 \ell^{12/25}\le d\le\sqrt\ell.
\end{equation}
Let $K=\F_p[z]/(g_0)$ be given by an arbitrary irreducible polynomial of degree $d$. The input is a smooth ordinary Tate curve $E/K$ with $j(E)\in\F_p\setminus\{0,1728\}$, its marked point $P=(0,0)$ of exact order $\ell$, and a valid selected radical $\alpha\in K$ as in~\eqref{eq:radical}. Assume that the actual local order $\End(E)\otimes\Z_\ell$ is the ring of integers of the unramified quadratic extension of $\Q_\ell$.

There is a Las Vegas algorithm for the complete selected-root output in expected
\begin{equation}\label{eq:inert-bit}
 \ell^{1+o(1)}d^{-1/3}
\end{equation}
bit operations. The cost includes construction of a compact signed representation of the normalized quotient map. Neither the target curve, a previously constructed descending map, auxiliary torsion data nor an endomorphism-ring basis is supplied. No expanded degree-$\ell$ rational map is required. The conclusion holds for the original specified root, not just for some point of the dual fiber.
\end{theorem}

The single-block version of Theorem~\ref{thm:main} gives the same complete output in $d\ell^{1/2+o(1)}$ bits using fast arithmetic in this very field. The ratio of the new upper bound to that baseline is $\ell^{1/2+o(1)}/d^{4/3}$. Writing $d=\ell^\theta$, the exponents are $1-\theta/3$ and $1/2+\theta$, with a gap of at least $7/50$ on~\eqref{eq:inert-drange}. In particular there are infinite families with $3\sqrt\ell/4<d<\sqrt\ell$ (Section~\ref{sec:inert-existence}), for which the exponents are $5/6$ and $1$. These are comparisons of upper bounds, not lower bounds for other algorithms or measured speedups. Dividing the bit costs by the bit size of a $K$ element does not turn the new algorithm into a black-box field-operation algorithm: fast modular composition uses the explicit finite-field presentation.

\subsection{The prime-field model and the scalar Frobenius}\label{sec:inert-model}
Write $q=p^d$. Since $j\ne0,1728$ and $d$ is odd, exactly one of the two prime-field quadratic twists of a short model with this $j$ becomes isomorphic to the input over $K$. Denote the chosen short model by $E_0:y^2=x^3+A x+B$, and transport the marked point to it, still denoted $P$. Let $\pi$ be its $p$-Frobenius, with trace $t_0$. In this section $\phi:E_0\to C$ is the normalized short quotient by $H=\langle P\rangle$; the letter $x_{\rm Tate}$ continues to refer to the original input model.

\begin{lemma}[Consequences of the input promises]\label{lem:inert-frob}
There is a scalar $\lambda\in\F_\ell^\times$ of exact order $d$ with $\pi|_{E_0[\ell]}=[\lambda]$ and $\lambda^2=p\bmod\ell$. Every order-$\ell$ line is defined over $\F_p$, and the chosen quotient $C$ and $\phi$ are defined there. Moreover, with $a$ the representative of $t_0/2\bmod\ell^2$,
\begin{equation}\label{eq:inert-frob2}
 A_0=(\pi-[a])/[\ell^2]\in\End(E_0),\quad
 \Delta=(t_0^2-4p)/\ell^4=\operatorname{disc}(\Z[A_0]),
\end{equation}
and $\pi_C-[a]=[\ell]\phi A_0\dual\phi$, where $\pi_C$ is the $p$-Frobenius of $C$. In particular $p\ge 3\ell^4/4$. Both curves have full rational $\ell$-torsion over $K$, and $\pi_C$ acts on that torsion by $\lambda$.
\end{lemma}
\begin{proof}
The local order acts on $E_0[\ell]$ through the field $\F_{\ell^2}$, and the torsion is one-dimensional over this field. Since $\pi^dP=P$, multiplication by $\pi^d$ on the whole torsion is the identity. As $d\mid\ell-1$, every $d$th root of unity in $\F_{\ell^2}$ belongs to $\F_\ell$. Thus $\pi$ is the scalar $\lambda$, whose square is $p$ by the determinant of Frobenius. The oddness of $d$ and the order of $p$ give $\ord(\lambda)=d$. The rationality of every kernel line and its normalized quotient follows.

The valid radical gives a rational $B_*$ with $\dual\phi B_*=P$ and $[\ell]B_*=\phi P=O$ by the equivariant correspondence of~\cite{DecruAll}. The dual kernel is isomorphic over $K$ to $\mu_\ell$, hence rational since $\ell\mid p^d-1$. Together these points generate $C[\ell]$. It follows that $(\pi^d-1)/[\ell]$ and $(\pi_C^d-1)/[\ell]$ are integral endomorphisms, intertwined by $\phi$. The first preserves $H$; multiplication by an element of $\F_{\ell^2}$ preserving an $\F_\ell$-line must be scalar. Write $\pi=[\lambda_0]+[\ell]T$ for the least positive representative $\lambda_0$ of $\lambda$. Then
\[
 (\pi^d-1)/[\ell]\equiv
 [ (\lambda_0^d-1)/\ell]+[d\lambda_0^{d-1}]T\pmod\ell.
\]
The coefficient of $T$ is a unit, so $T$ is scalar modulo $\ell$. Taking traces identifies the scalar of $\pi$ modulo $\ell^2$ as $a$. This proves~\eqref{eq:inert-frob2}; conjugating through the quotient gives the formula on $C$. The discriminant is that of an imaginary quadratic order, at most $-3$, giving the lower bound on $p$.
\end{proof}
The same argument applies to all lines: the source congruence in~\eqref{eq:inert-frob2} implies $\pi_{C_1}\equiv[\lambda]\pmod\ell$ on the quotient $C_1$ by any line. Hence $C_1[\ell]$ is rational over $K$ and every radical branch exists there. No line is stable under the entire local order, so all these maps are genuinely descending. In particular the method of Section~\ref{sec:ordinary} fails for each line. The marked point has minimal field of definition $K$ on the prime-field model. Even its original Tate coefficients cannot both lie in a proper subfield: conjugating the isomorphism to the short model would then send $P$ to $\pm P$ under a smaller Frobenius power, impossible because $\lambda$ has odd order $d$ and $j\ne0,1728$.

\paragraph{Model recovery and input costs.}
Here and below a $K$ operation with fast arithmetic costs $d\ell^{o(1)}$ bits. We will also need modular composition of degrees $O(d)$ in $d\ell^{o(1)}$ bits; the precise reduction used is given in Section~\ref{sec:inert-compose}. Precompute $z^p\bmod g_0$ and use binary composition for $z^{p^i}\bmod g_0$. Applying a Frobenius power takes one modular composition. Products or sums of successive Frobenius conjugates can be doubled in length by applying the appropriate Frobenius power to a partial product or sum. Thus traces and norms to $\F_p$ cost $d\ell^{o(1)}$ bits. For a nonzero $x\in K$, write $d=2h+1$ and set
\[
 w=x^{((p+p^2)/2)\sum_{i=0}^{h-1}p^{2i}}.
\]
This is evaluated by a conjugate product and a short exponentiation, not by an ordinary binary chain of length $d\log p$. Then $xw^2=\Nm_{K/\F_p}(x)$. A square root of this norm in the prime field, divided by $w$, is a square root of $x$; absence of a square root of the norm proves absence over $K$. Thus square-root testing and extraction for the model recovery cost $d\ell^{o(1)}$ expected bits.

Complete the square and translate by $h_0=(a_1^2+4a_2)/12$ to get $X=x+h_0$, $Y=y+(a_1x+a_3)/2$ and short coefficients $A_*,B_*$. With $k_0=j/(1728-j)$, try $(A,B)=(3k_0\nu^2,2k_0\nu^3)$ for $\nu=1$ and a nonsquare of $\F_p$. Check the scaling $X=v^2x_0$, $Y=v^3y_0$ by taking a square root of $v^2=B_* A/(A_* B)$ in $K$ and verifying both coefficients. The two signs yield equivalent computations with the transported $P$. For normalized short quotient coefficients $A',B'$, the corresponding long quotient has
\begin{equation}\label{eq:inert-back}
 a'_4=a_4+v^4(A'-A),\qquad
 a'_6=a_6+v^6(B'-B)+h_0v^4(A'-A),
\end{equation}
retaining $a_1,a_2,a_3$. The inverse transformation on the quotient point has the same sign convention; the differential scalings on the two sides cancel. Equation~\eqref{eq:tate-change} then gives the next Tate model.

Counting points by Schoof over $\F_p$ verifies ordinarity. If desired, the inert local-order promise can be checked by testing divisibility of $2\pi-[t_0]$ by $[\ell^i]$ using~\cite[Proposition~6.6 and Example~6.7]{RobertHD}, always starting from the original expression. The maximum $i$ is bounded by the valuation of its norm; the primitive trace-zero element spans the trace-zero summand of the local order, and its square being nonsquare modulo $\ell$ is the required inertness test. This takes $(\log\ell)^{O(1)}$ bits in the prime field. It does not require the discriminant $\Delta$ itself to be prime to $\ell$. Irreducibility of $g_0$ can be checked by the usual gcd tests with $z^{p^{d/r}}-z$ for primes $r\mid d$ and the final Frobenius identity, using the same fast composition. Factoring $d$ by trial division costs $\sqrt d\,\ell^{o(1)}$ bits and allows verification of its specified order. The marked order and radical equation are checked by binary scalar multiplication and division-polynomial recurrences. The total input-stage cost is $d\ell^{o(1)}$ expected bits. Root extraction of the selected radical is excluded, as throughout the paper; the square roots used in model recovery and point sampling are included.

\subsection{Small-prime blocks and first-quotient evaluation}
Write $G_0=\langle\lambda\rangle\subset\F_\ell^\times$, $s_0=(\ell-1)/d$. The label $n^d\bmod\ell$ identifies the coset $nG_0$. The nonzero points of $H$ fall into $s_0$ Frobenius orbits, each of length $d$. We count both positive and negative kernel points: because $d$ is odd, they lie in distinct orbits.

\begin{lemma}[Small-prime representatives]\label{lem:inert-smallprimes}
For $m=\lfloor d^{1/3}\rfloor$, primes at most $m$ represent at least $\Omega(m/(\log m)^2)$ distinct cosets of $G_0$, as the parameters tend to infinity.
\end{lemma}
\begin{proof}
Let $J$ be the number of ordered pairs of distinct such primes $(u,v)$ with $u/v\in G_0$ modulo $\ell$. Some two-coloring has at least $J/4$ pairs with numerator in the first color and denominator in the second. Products of three such fractions, with repetition allowed, are reduced fractions with numerator and denominator at most $m^3\le d$. Two equal residues modulo $\ell$ must give equal fractions: the cross-products are at most $d^2<\ell$. Unique factorization gives at most $(3!)^2$ ordered triples per value, and there are at most $d$ residues in $G_0$. Thus $(J/4)^3\le36d$ and $J=O(m)$. If $e_i$ counts the primes in coset $i$, the prime number theorem gives $\sum e_i\asymp m/\log m$ while $\sum e_i^2=\sum e_i+J=O(m)$. Cauchy--Schwarz proves the claim.
\end{proof}

Keep one small prime per represented coset in a set $S$, of size $h=d^{1/3-o(1)}$ (equivalently use the lower bound in Lemma~\ref{lem:inert-smallprimes}). Each round chooses a uniform independent $b_0\in\F_\ell^\times$ and retains the subset $I\subset S$ for which $b_0jG_0$, $j\in I$, has not occurred in earlier rounds. Record these cosets and stop once all are covered. A fixed coset is hit with probability $h/s_0$ per round, so
\[
 \Pr(\text{some coset missing after }k\text{ rounds})
 \le s_0\exp(-kh/s_0).
\]
The expected number of rounds is $O((s_0/h)\log(2s_0))$, and the cost of the sieve, registration by $d$th powers, and all trials including empty blocks is $s_0\ell^{o(1)}$ bits. No generator of the multiplicative group or factorization of $\ell-1$ is needed. The masks can be arbitrary subsets of $S$; this feature is essential to avoid repeated contributions. One may enlarge the candidate primes to $3d^{1/3}$ and include 1 as in the implementation; the cost and proof of a lower bound on distinct cosets are unchanged. Bounded small parameters may instead be evaluated directly.

\paragraph{Functions to sum.}
Put $f(X)=X^3+A X+B$, $t(X)=3X^2+A$ and $v(X)=2f(X)$. For $T\in H\setminus\{O\}$ write $x_T=x(T)$. On short models the normalized V\'elu coefficients are
\begin{equation}\label{eq:inert-coeffs}
 A'=A-5\sum_T t(x_T),\qquad
 B'=B-7\sum_T(5x_T^3+3Ax_T+2B).
\end{equation}
If $W=(w,y_W)$ is a nonzero auxiliary point of order prime to $\ell$, pairing $T,-T$ in the translated V\'elu sums gives
\begin{align}
 X_\phi(W)&=w+\sum_T\left(\frac{t(x_T)}{w-x_T}+\frac{v(x_T)}{(w-x_T)^2}\right),\label{eq:inert-x}\\
 Y_\phi(W)&=y_W\left(1-\sum_T\left(\frac{t(x_T)}{(w-x_T)^2}+\frac{2v(x_T)}{(w-x_T)^3}\right)\right).\label{eq:inert-y}
\end{align}
The second formula follows by differentiating the first, since $\phi$ has normalized differential. These formulas count all nonzero kernel points, not one per sign pair. The sign of the forward image is retained; denominators are nonzero because $W\notin H$.

Suppose $W$ is defined over $L=\F_{p^e}$, where $e=(\log\ell)^{O(1)}$ (take $e=1$ for coefficients). Work in the rank-$d$ finite \'etale algebra
\begin{equation}\label{eq:inert-tensor}
 \mathcal A=K\otimes_{\F_p}L=L[z]/(g_0),\qquad
 \tau=\sigma\otimes1,\quad \sigma:x\mapsto x^p\text{ on }K.
\end{equation}
The kernel coordinates are inserted from the first factor and the evaluation coefficients from the second. For any of the rational summands $R$ in~\eqref{eq:inert-coeffs}--\eqref{eq:inert-y}, with the sign of the ordinate correction included as appropriate,
\begin{equation}\label{eq:inert-trace}
 \sum_T R(x_T)=\operatorname{Tr}_{\mathcal A/L}
 \left(\sum_{(b_0,I)}\sum_{j\in I}R\bigl(x([j]V_{b_0})\bigr)\right),
 \qquad V_{b_0}=[b_0]P.
\end{equation}
Indeed $\operatorname{Tr}_{\mathcal A/L}=\sum_{i=0}^{d-1}\tau^i$: on pure tensors this is the trace of $K/\F_p$ times the second factor, and linearity proves the general identity. Each coset was retained exactly once; its $d$ conjugates account for its orbit. Crucially $\tau$ fixes the auxiliary evaluation point. Each denominator is a unit, since it is nonzero in every geometric component.

If $g=\gcd(d,e)>1$, $\mathcal A$ is a product of $g$ fields of relative degree $d/g$. Passing to just one compositum component and taking its relative trace would lose the other components. Equation~\eqref{eq:inert-trace} takes the trace of the entire rank-$d$ algebra, without factoring $g_0$ over $L$ or choosing compatible embeddings of large fields. The trace can be computed by doubling and composition with $z^p\bmod g_0$ while fixing $L$.

\paragraph{Combining a block before substitution.}
On $E_0$, write $x([j]V)=N_j(x(V))/D_j(x(V))$, using division polynomials with degrees $j^2,j^2-1$. All these polynomials up to $3d^{1/3}+1$ are prepared by the standard recurrence, reducing even-index expressions using $y^2=f(x)$. Their total degree is $O(d)$, so fast polynomial multiplication gives $d\ell^{o(1)}$ preprocessing bits. At $j=1$ use $(N_1,D_1)=(X,1)$. None of the denominators vanishes at a block point, since $j$ is not a multiple of $\ell$.

For each mask, combine $R(N_j/D_j)$ by a balanced rational-sum tree \emph{over $L$}, before any evaluation in $\mathcal A$. To be explicit, for the forward images set
\[
 M_j=wD_j-N_j,\quad T_j=3N_j^2+A D_j^2,\quad
 V_j=2D_j^3 f(N_j/D_j).
\]
The horizontal correction and the negative derivative correction in~\eqref{eq:inert-x}--\eqref{eq:inert-y} have the common denominator $M_j^3D_j$ and numerators $(T_jM_j+V_j)M_j$ and $-D_j(T_jM_j+2V_j)$, respectively. The coefficient sums are even simpler. Thus the total leaf degree of each tree is $O(\sum_{j\le3d^{1/3}}j^2)=O(d)$, and the total degree at each tree level is also $O(d)$, even if no cancellation is performed. This costs $d\ell^{o(1)}$ bits over $L$ because $e$ is polylogarithmic. Computing $V_{b_0}$ by a binary chain takes $O(\log\ell)$ group operations over $K$. Substituting $x(V_{b_0})$ into the constant number of resulting polynomials requires only a constant number of modular compositions, followed by inversion of units in $\mathcal A$. In particular we do not generate one length-$d$ vector for every prime in a block.

\subsection{Fast composition in the explicit power basis}\label{sec:inert-compose}
For clarity, we state the precise bit-cost ingredient used in the preceding calculation. The approach is that of Kedlaya--Umans~\cite{KU}, with the finite-field multipoint bound of Bhargava--Ghosh--Guo--Kumar--Umans~\cite[Theorem~1.1]{BGGKU}. To compute $F(U)\bmod g_0$, with $\deg F=O(d)$ and $\deg U<d$, choose $D=2^{\lceil\sqrt{\log_2 d}\rceil}$. Split the exponents of $F$ into base-$D$ digits, obtaining a polynomial in $v_0=O(\sqrt{\log d})$ variables of individual degree less than $D$, with $D^{v_0}=d^{1+o(1)}$. The inner arguments $U^{D^j}\bmod g_0$ are obtained successively using fast arithmetic. Before reduction, the substituted polynomial in $z$ has degree less than $v_0Dd$. Take sufficiently many distinct interpolation points in $L$, which is possible by $p\ge3\ell^4/4$. First evaluate the inner polynomials at those points by univariate multipoint evaluation. Then use the multivariate algorithm once, interpolate the resulting univariate polynomial and reduce modulo $g_0$. All of these steps, including polynomial arithmetic, cost
\[
 (D^{v_0}+v_0Dd)^{1+o(1)}\operatorname{poly}(v_0,D,\log|L|)
 = d\ell^{o(1)}
\]
bits. This argument works for the product algebra~\eqref{eq:inert-tensor}, since composition is simply reduction of polynomials. Inversion of a unit uses the extended Euclidean algorithm with fast polynomial arithmetic. The same composition bound supplies the fast Frobenius powers used in Section~\ref{sec:inert-model}. No free conversion from a black-box field is assumed; all operations take place in the given power basis or the stated auxiliary algebra.

\paragraph{Total first-quotient cost.}
Summing the costs of the masks, block starts, substitution, addition and final trace gives
\begin{equation}\label{eq:inert-first-cost}
 \ell^{o(1)}\left(s_0+d+\frac{s_0d}{d^{1/3}}\right)
 =\ell^{1+o(1)}d^{-1/3}.
\end{equation}
The same bound applies when polynomially many in $\log\ell$ auxiliary points are requested, in separate polylogarithmic-degree fields, since the orbit cover is reused. It includes computing the signed images, not just the quotient's $j$-invariant or a kernel polynomial. The first map's interpolation data are now known. No branch computation has yet used the value of $\alpha$.

\subsection{Constructing homogeneous circuits in small fields}
\label{sec:inert-circuit}
It remains to show that the first-quotient bound can be maintained while converting its interpolation data into a signed evaluator and recovering the original branch. A black-box appeal to a bound polynomial in $\log q$ would not suffice: $\log q=d\log p$. We describe a construction whose substantial linear algebra is over $\F_p$ or auxiliary fields of degree polylogarithmic in $\ell$. Its geometric ingredients are the polarized padding and efficient representations of~\cite{RobertHD}, and the section and theta-group constructions of~\cite{Mumford}.

\paragraph{Three represented maps.}
We require $\phi$ and its dual, as well as the two integral endomorphisms
\begin{equation}\label{eq:inert-F1}
 F_{1,L}=(\pi_L-[\lambda_0])/[\ell],\qquad L=E_0,C,
\end{equation}
where now $L$ denotes an elliptic curve and $\pi_L$ is its $p$-Frobenius. Their integrality follows from Lemma~\ref{lem:inert-frob}. For $f=\phi:E_1\to E_2$ set $n=\ell$; for either endomorphism take $E_1=E_2=L$ and $n=(p-\lambda_0 t_0+\lambda_0^2)/\ell^2$. These are positive integers bounded by a fixed power of $\ell$. The endomorphism degrees are prime to $p$: $t_0\equiv2\lambda_0\pmod\ell$, so $t_0-\lambda_0\ne0$, and $|t_0-\lambda_0|<p$ by the lower bound on $p$. Hence neither factor of $\lambda_0(\lambda_0-t_0)$ vanishes modulo $p$.

For a map $f$ of degree $n$, take a squarefree product $M>n$ of successive primes $r>16$ not dividing $pn\ell$, stopping at the first crossing. The largest such prime is $O(\log\ell)$, since the omitted primes have total logarithmic weight $O(\log\ell)$; $M=O(n\log\ell)$. For each $r\mid M$ find a basis of $E_1[r]$ in a field of degree at most $|\operatorname{GL}_2(\F_r)|<r^4$ over $\F_p$. This is done by factoring small division polynomials and testing independence. These operations, and conversions among the small fields, take expected $(\log\ell)^{O(1)}$ bits. We also obtain full signed data on $E_1[3]$ and $E_2[3]$ for terminal calibration.

For $f=\phi$, the signed forward images of the small bases have been computed within~\eqref{eq:inert-first-cost}. Since $r\nmid\ell$, the images form bases on the target and the identity $\dual\phi\phi=[\ell]$ supplies the signed dual data. This also works for $r=3$. For the two endomorphisms in~\eqref{eq:inert-F1}, compute their values on small torsion directly by Frobenius, short integer scalars and inversion of $\ell$ modulo $r$; for the adjoint use $\dual\pi_L=[t_0]-\pi_L$. On the extra three-torsion, both maps can be evaluated this way even if $3\mid n$. No points of order $\ell^2$ need to be adjoined to construct~\eqref{eq:inert-F1}.

\paragraph{Polarized padding.}
Use the expected polynomial-time four-square algorithm of Pollack--Trevi\~no~\cite{PT} to obtain an integral four-square matrix $D$ with $D^tD=DD^t=(M-n)1_4$. On $X=E_1^4\times E_2^4$, with product polarization, set
\begin{equation}\label{eq:inert-padding}
 \Phi=\begin{pmatrix}D&-\dual f\,1_4\\ f\,1_4&D^t\end{pmatrix},
 \qquad \Phi^\dagger\Phi=\Phi\Phi^\dagger=[M].
\end{equation}
Each small-prime part of its kernel can now be computed by fixed-dimensional linear algebra on the two small torsion bases. It is maximal isotropic at level $r$, of order $r^8$, because $M$ is squarefree and is the polarization multiplier. The kernel parts are defined over $\F_p$. Factor the quotient by these parts in succession; after a prefix, use the images of the next original small basis to specify the next kernel. We need a \emph{homogeneous} circuit for this chain, not just separate projective point values, to evaluate the function ratios of Section~\ref{sec:represented}.

\paragraph{Recovering a layer using translations.}
Consider one step $u:Y\to Z$ of multiplier $r$, with $g=8$ fixed. On both sides use the fourth power $\mathcal L$ of a symmetric principal line bundle and its complete section embedding. The pullback of the target bundle is $\mathcal L_Y^{\otimes r}$; the possible discrepancy of symmetric representatives is killed by the fourth power. We need the sections of this bundle in the form of degree-$r$ polynomials in the current coordinates. For completeness, the generation used here can be obtained from the addition formula for symmetric line bundles. Write $\Theta$ for a symmetric principal bundle and $H=\mathcal L^{\otimes 2^i}$, $N_0=\Theta^{\otimes 2^{i+1}}$. The map $(x,y)\mapsto(x+y,x-y)$ pulls back $N_0\boxtimes N_0$ to $H\boxtimes H$. Replacing the factors by $N_0\otimes\eta,N_0\otimes\eta^{-1}$ for $\eta\in\operatorname{Pic}^0[2]$ gives the same pullback. Restricting to the diagonal yields the spaces of pullbacks under $[2]$ of sections of $N_0\otimes\eta$ (the second factor can be chosen nonzero at zero, since it is basepoint-free). These spaces span $H^0(H^{\otimes2})$ by the character decomposition of $[2]_\ast\mathcal O$. Thus multiplication spans the successive powers of two. From exponent 16 onward the Castelnuovo--Mumford multiplication lemma applies, using the vanishing of higher cohomology of the positive powers of $\mathcal L$ and $g=8$. Consequently the degree-$r$ coordinate monomials span for every auxiliary $r>16$; Riemann--Roch gives dimension $N_r=(4r)^g$. This is the section-generation ingredient of the level-four construction, also following from~\cite[Sections~1, 4]{Mumford}.

Suppose the prefix $\rho:X\to Y$ has already been computed homogeneously, with multiplier $a_0$. Sample points $x$ on the original product $X$ and evaluate the degree-$r$ monomials at $\rho x$. Retain independent monomials until their evaluation rank is $N_r$, and denote the corresponding column by $v(\rho x)$. Since $g$ is fixed, the number of monomials in $4^g$ coordinates of degree $r$ is polynomial in $r$ (with a large fixed exponent). As in Section~\ref{sec:represented}, one may prune during enumeration. A rank certificate is essential, not merely a fit on a few sampled values.

For each generator $T=\rho(t)$ of the current kernel, pair $v(\rho x)$ with $v(\rho(x+t))$. Kernel translations act on the projective section embedding of $\mathcal L^{\otimes r}$. A projective frame, consisting of $N_r$ independent columns and one column having all coordinates nonzero in their basis, determines the matrix of this action up to scalar. Similarly recover the negation matrix by comparing $x$ and $-x$. Call arbitrary invertible representatives $A_T,J_0$. The projective identities give
\[
 A_T^r=b_T I,\qquad J_0 A_T J_0^{-1} A_T=c_T I,
 \qquad c_T^r=b_T^2.
\]
The normalized matrix
\begin{equation}\label{eq:inert-linearize}
 T_*=c_T^{(r-1)/2}b_T^{-1}A_T
\end{equation}
satisfies $T_*^r=I$ and $J_0T_*J_0^{-1}=T_*^{-1}$. In its projective class this simultaneous normalization is unique, since a ratio of two lifts must have both order dividing $r$ and order dividing two. No root extraction is used.

The compatibility of these normalized matrices is important. Identifying the line bundle with $u^*\mathcal L_Z$ gives a canonical kernel action on its fibers, acting trivially on the corresponding target fiber. Symmetric negation conjugates each translation to its inverse. Thus the canonical matrices satisfy both normalization identities and uniqueness identifies~\eqref{eq:inert-linearize} with them. In particular the recovered matrices commute. The rows fixed by all the translations are exactly the sections descending to the target bundle: this is descent for the finite \'etale quotient, or can be checked over an \'etale open set trivializing its fibers. Their space has dimension $4^g$. A basis of that space applied to $v$ gives a genuine basepoint-free homogeneous tuple of degree $r$, with one consistent scale at all inputs. This computes the next quotient and its coordinates without first having its point evaluator. The construction can be iterated without expanding the composition into a dense degree-$M$ polynomial tuple.

\paragraph{Sampling and the field of the coefficients.}
On $X$, a nonzero section pulled back through the prefix has degree $4ra_0$ on each elliptic factor. For a uniform product sample its probability of vanishing is at most $4gra_0/H_0$, where $H_0$ is the smaller of the two elliptic group sizes in the sampling field. To see this, expand on the first factor in a basis of sections; at least one coefficient section on the remaining factors is nonzero. Induction and the divisor bound on the first factor give the estimate. Before full rank is achieved, some nonzero section vanishes on all old samples. A sufficiently large sampling field makes the next rank increase with probability at least $1/2$; for the last frame column apply a union bound over the $N_r$ coordinate hyperplanes. Since $ra_0\le M=\ell^{O(1)}$ and $N_r$ is polylogarithmic, a fixed-degree extension of $\F_p$ is sufficient by Hasse's bound. All rank and frame conditions are checked. Sampling on the original product avoids any need to sample on an abstract high-dimensional target.

At a layer use the compositum only of this fixed-degree field and the field of its small original torsion data, of degree polylogarithmic in $\ell$. The kernel is Frobenius-stable, and the normalized matrices and their common fixed space respect Frobenius. Using the current prime-field monomial basis, row reduction gives the fixed row space over $\F_p$ (its reduced row-echelon form is unique). Induction therefore places every layer's homogeneous coefficients over the prime field. The field degrees are not multiplied over all layers. All the sampling, linear algebra and arithmetic here cost expected $(\log\ell)^{O(1)}$ bits because dimension is fixed, all primes are small, and there are only $O(\log\ell)$ layers. The cost of the substantial matrices can be very large in practice.

\paragraph{Terminal signed identification.}
The final quotient has the kernel of~\eqref{eq:inert-padding}; it differs from the stated product target by a polarized isomorphism. In the complete level-four embeddings this isomorphism is projective linear. Since $3\nmid M$, use the extra three-torsion bases to obtain the images under both the composed chain and the actual signed matrix~\eqref{eq:inert-padding}. Solve linear cross-product equations for a nonzero terminal coordinate transformation. For uniqueness, compare with the true transformation. The coordinate cross-products are sections of degree two in the level-four coordinates; on the product target they have degree eight on each elliptic factor. The target three-torsion grid contains nine points on each factor. Vanishing on the grid forces the sections to vanish identically, by successive restriction to the factors. Since the true tuple has no base point, the ratio is a global regular function and hence a single nonzero constant. The terminal transformation is therefore fixed including signs and factor order. The solution, defined projectively over $\F_p$, can be scaled over $\F_p$ by linear algebra.

The resulting circuit $\widetilde\Phi$ is homogeneous of degree $M$. Inserting into a single source factor and projecting from the terminal product yields signed evaluations of $f$ and $\dual f$. In particular this constructs a compact signed representation of the first descending map, and of both endomorphisms in~\eqref{eq:inert-F1}. Their total construction cost beyond the paid first-quotient data is expected $(\log\ell)^{O(1)}$ bits. Each evaluation on $K$ costs $d\ell^{o(1)}$ bits, since the circuit has only polylogarithmically many field operations. This explicit accounting is what allows the large extension degree in~\eqref{eq:inert-drange}.

\subsection{Recovering the same radical branch at the new cost}
\label{sec:inert-label}
We now specialize the label construction of Section~\ref{sec:represented} to the present family, including the costs of sampling a rational fiber and of selecting its specified point. In particular we do not invoke a general large-field logarithm or multiply points by a long integer of $\Theta(d\log p)$ bits.

\paragraph{Sampling torsion by divided Frobenius.}
For $L=E_0,C$, let $a_i$ be the least nonnegative representative of $\lambda^i\bmod\ell$. With
\[
 F_{i,L}=(\pi_L^i-[a_i])/[\ell],
\]
the integrality follows from scalar Frobenius on $L[\ell]$. Starting from~\eqref{eq:inert-F1}, use
\begin{equation}\label{eq:inert-frob-rec}
 F_{i+j,L}=\pi_L^i F_{j,L}+[a_j]F_{i,L}
             +[(a_i a_j-a_{i+j})/\ell].
\end{equation}
On a fixed point a binary chain needs only $O(\log d)$ recursions; each uses a fast Frobenius power and short scalar multiplications. In particular $F_{d,L}=(\pi_L^d-1)/[\ell]$ sends $L(K)$ onto $L[\ell]$. Its image is killed by $\ell$, and for any geometric point $T\in L[\ell]$ take a geometric preimage $R$ under the nonzero isogeny $F_{d,L}$. Then $(\pi_L^d-1)R=[\ell]T=O$, so $R$ is rational. This proves surjectivity without computing geometric division points.

Uniform sampling of rational points is accomplished by uniform selection among $2q+1$ slots (two ordinate choices per abscissa and one for infinity), rejecting impossible or duplicate slots. Hasse's bound and the square-root algorithm of Section~\ref{sec:inert-model} give constant expected trials and $d\ell^{o(1)}$ bit cost. Applying $F_{d,L}$ gives uniform rational $\ell$-torsion. Choose $Q\in E_0[\ell]$ until $U=\phi Q\ne O$ and $R\in C[\ell]$ until $\dual\phi R\ne O$; both acceptance probabilities are $1-1/\ell$. Then $U$ generates the dual kernel. Solve $\dual\phi R=[c_1]P$ for $c_1\in\F_\ell^\times$ and set $B_0=[c_1^{-1}]R$. This yields a rational lift of $P$. It is still only a fiber origin, not necessarily the chosen point.

\paragraph{Absolute labels.}
For a rational dual lift $B_*$, the divisor function $h_{\phi,B_*}$ and its absolute label are as in~\eqref{eq:label}, using the original Tate abscissa. The prime-field circuit for $\phi$ in Section~\ref{sec:inert-circuit} supplies exactly the common-scale evaluator required by~\eqref{eq:J}: use the matrix~\eqref{eq:inert-padding} for $f=\phi$, set $Y$ to $B_*$ in the first $C$ slot, and $V=[M^{-1}\bmod\ell]\Phi^\dagger Y$. The first $E_0$ slot of $V$ is $v=[M^{-1}\bmod\ell]P$. With the product sections and embedding of~\eqref{eq:J}, the two restrictions of $Q_0$ have divisor ratio $4(MD_v-\phi^*D_{B_*})$. Multiplying by the fourth power of the Miller function of divisor $M[-v]-[-P]-(M-1)[O]$ gives
\[
 \tfrac14\divi(J)=MD_v-\phi^*D_{B_*}
                  +M[-v]-[-P]-(M-1)[O]
                =D_P-\phi^*D_{B_*}.
\]
Thus $J\eqc h_{\phi,B_*}^4$. The scalar cancels in the translation ratio. Here $\ell$ is odd, so we may use an alternative to fourth division: take integers $s_4,t_4$ with $4s_4+\ell t_4=1$. If $D_\alpha=\alpha^\ell$ is the input radicand, then
\begin{equation}\label{eq:inert-label-exact}
 C_4=\frac{J(Z)}{J(Z+P)x_{\rm Tate}(Z+P)^4},\qquad
 \alpha_{B_*}=C_4^{s_4}D_\alpha^{t_4}.
\end{equation}
Indeed $C_4=\alpha_{B_*}^4$ and $D_\alpha=\alpha_{B_*}^\ell$, by the same Decru correspondence and calibrated-trace identity proved in Section~\ref{sec:trace}. This calculation recovers the actual absolute label, not a relative label or an unspecified fourth root. The sections and arguments can be chosen generically in $K$ and tested for regularity; the forbidden arguments are $O(M+\ell+\log M)$ geometric points by their divisor degrees, so rejection has bounded expected cost for large parameters. All circuit evaluations, Miller chains and short exponentiations in~\eqref{eq:inert-label-exact} cost $d\ell^{o(1)}$ bits. No expansion of the full calibrated trace is performed in this stage.

Compute the two labels of $B_0$ and $B_0+U$, and put $\zeta=\alpha_{B_0+U}/\alpha_{B_0}$. As in Section~\ref{sec:represented}, the chord-divisor identity for $D_{B+U}-D_B-D_U$ shows that the ratio of labels on translating by $U$ is independent of $B$: the extra pullback function cancels in the translation by $P$. The label bijection then gives exact order $\ell$ for $\zeta$. Solve
\begin{equation}\label{eq:inert-select}
 \zeta^i=\alpha/\alpha_{B_0},\qquad P'_\alpha=B_0+[i]U.
\end{equation}
The result is uniquely the point selected by the input root. Converting by~\eqref{eq:inert-back} and~\eqref{eq:tate-change} gives the original normalized long model, the signed coordinates, and the complete next parameters.

\paragraph{Both scalar computations below the main term.}
We give the algorithm and its cost for the two short cyclic relations, the first in $\langle P\rangle$ and the second in $\mu_\ell(K)$. Frobenius acts by $\lambda$ and $p\bmod\ell$ respectively, of order $d$ and generating the same subgroup $G_0$. Write a nontrivial relation as $Y=[i]X$ in additive notation (exponentiation in the multiplicative case). Choose independently on both sides $h_1=\lceil\sqrt{s_0}\rceil$ random nonzero exponents with distinct cosets modulo $G_0$, detected by $d$th powers. In the space of $s_0$ cosets these are independent uniform subsets of size $h_1$; multiplication by the unknown $i$ permutes them. The probability of no common orbit between the two tables is at most $\exp(-h_1^2/s_0)$.

For a point use its abscissa, and for a multiplicative element use its field value. For each such coordinate $u$ classify the Frobenius orbit by the value $\Nm_{K/\F_p}(z_0-u)$, with one uniform $z_0\in\F_p$. Different coordinate orbits have different monic norm polynomials, of degree $d$. Accidental equalities therefore have total probability $O(h_1^2d/p)=o(1)$ by Lemma~\ref{lem:inert-frob}. For point coordinates, negative points may share a coordinate orbit; either match is useful. Find the first matching pair and, on failure of the subsequent check, restart rather than testing all pairs. The probability of a useful match is bounded below.

For matching $[a]X,[b]Y$ find the Frobenius displacement $j$ using baby and giant steps of lengths $\lceil\sqrt d\rceil$ on the orbit of length $d$, comparing coordinates. Each step is a Frobenius power, not exponentiation with a length-$d$ scalar. If $\kappa$ is the action scalar, the candidate is $i=\kappa^j a/b\bmod\ell$ (allow its negative for point coordinates). Verify the original relation. All successful answers are exact and the expected number of restarts is bounded. Together the two scalar computations cost
\begin{equation}\label{eq:inert-log-cost}
 d\ell^{o(1)}(\sqrt{\ell/d}+\sqrt d)\le\ell^{3/4+o(1)}.
\end{equation}
The latter inequality follows from $d\le\sqrt\ell$. This is less than~\eqref{eq:inert-first-cost} throughout the input interval. In particular neither scalar computation consumes $\sqrt\ell$ full $K$ operations. The argument uses no heuristic smoothness hypothesis. All final identities are verified algebraically.

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}lp{.35\linewidth}@{}}
\toprule
Stage & Expected bit budget \\
\midrule
Input, model, radicand verification & $d$ \\
Orbit registration, including rejected trials & $\ell/d$ \\
First quotient and signed small-torsion data & $\ell/d^{1/3}$ \\
Three homogeneous circuit constructions & $(\log\ell)^{O(1)}$ \\
Rational sampling, two absolute labels & $d$ \\
Two scalar relations & $\sqrt{\ell d}+d^{3/2}$ \\
Normalization and next Tate parameters & $d$ \\
\midrule
Single-block baseline, same output & $d\sqrt\ell$ \\
\bottomrule
\end{tabular}
\caption{Cost accounting for Theorem~\ref{thm:first-inert}, with factors $\ell^{o(1)}$ suppressed. All input-dependent preparation is included; the specified radical is supplied in both algorithms.}\label{tab:inert-budget}
\end{table}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:first-inert}]
The input reductions and the circuit evaluations use $d\ell^{o(1)}$ bits, and the three circuit constructions after interpolation use expected polylogarithmic bit time in $\ell$. The signed interpolation data, including the first normalized quotient, cost~\eqref{eq:inert-first-cost}. The two scalar relations cost~\eqref{eq:inert-log-cost}. Table~\ref{tab:inert-budget} lists all stages. Since $d\le\sqrt\ell$, the first-quotient budget is at least $\ell^{5/6+o(1)}$ in exponent and dominates these other bounds. The branch proof uses the absolute labels rather than merely verifying the dual equation; the same $\alpha$ is retained. The randomized parts (coverage, small-field factoring and sampling, linear algebra with certified rank, four-square padding and the scalar computations) either yield verified results or retry. This proves the expected Las Vegas bound~\eqref{eq:inert-bit}.
\end{proof}

\subsection{Infinite families and the scope of the improvement}\label{sec:inert-existence}
The family is not limited to individual CM fixtures. We give an existence argument, rather than a low-cost algorithm for generating suitable curves.

First there are infinitely many pairs of primes $(\ell,d)$ with $d\mid\ell-1$ and $d=\ell^{1/2+o(1)}$ satisfying~\eqref{eq:inert-drange}. For large $X$ take primes $d\in[Z,2Z]$ with $Z=\sqrt X/(\log X)^D$ and $D$ a sufficiently large constant. Apply Bombieri--Vinogradov (e.g.~\cite[Theorem~2.1]{BGGKU}) at $X$ and $2X$. The prime number theorem gives a summed main term
\[
 (\pi_{\rm primes}(2X)-\pi_{\rm primes}(X))
 \sum_{Z\le d\le2Z,\ d\text{ prime}}\frac1{d-1}
 \gg X/(\log X)^2,
\]
where $\pi_{\rm primes}$ counts primes. The summed absolute error is $O(X/(\log X)^3)$ for sufficiently large $D$, proving existence.

In fact one may ensure $3\sqrt\ell/4<d<\sqrt\ell$, allowing composite $d$. Use Maynard's fixed-residue-class theorem~\cite[Theorem~1.1, (1.3)--(1.5)]{Maynard} with $Q_1=X^{1/20}$, $Q_2=X^{9/20}$, and let $d=r_1r_2$, where the $r_i$ are primes in $[0.9Q_i,Q_i]$. The left sides $Q_1Q_2^2,Q_1^{12}Q_2^7,Q_1^{20}Q_2^{19}$ have respective $X$-exponents $0.95,3.75,9.55$, strictly below the corresponding bounds $0.99,3.99,9.99$ for sufficiently small fixed $\varepsilon$ (for instance $10^{-4}$). Apply the theorem for residue class 1 at $X$ and $11X/10$. The sum of errors is $O(X/(\log X)^5)$, while the main term is
\[
 (\pi_{\rm primes}(11X/10)-\pi_{\rm primes}(X))
 \prod_{i=1}^2\sum_{0.9Q_i\le r_i\le Q_i,\ r_i\text{ prime}}\frac1{r_i-1}
 \gg X/(\log X)^3.
\]
Thus infinitely many such pairs have $X<\ell\le11X/10$ and $0.81\sqrt X\le d\le\sqrt X$, as required. In both constructions $d$ is odd for sufficiently large parameters.

For either choice of $(\ell,d)$ choose a residue $\lambda$ of exact order $d$ modulo $\ell$. Of its least positive representative and that representative plus $\ell$, at least one, called $a$, satisfies $a^d\not\equiv1\pmod{\ell^2}$, by the nonzero derivative. Choose $1\le u_0<\ell$ so that $au_0$ is nonsquare modulo $\ell$. Use CRT and Linnik's theorem~\cite{Linnik} to take the least prime $p$ in the reduced residue class
\[
 p\equiv a^2\pmod{\ell^{12}},\qquad
 p\equiv1\pmod d,\qquad p\equiv3\pmod4.
\]
Since $1<a$ and $a^2<\ell^{12}$ for large $\ell$, the least such prime is greater than $\ell^{12}$ and is $\ell^{O(1)}$. Take $t_0=2a+u_0\ell^4<\sqrt p$. The imaginary quadratic algebra generated by a root $\pi$ of $X^2-t_0X+p$ contains $A_0=(\pi-a)/\ell^2$ of integral trace $u_0\ell^2$ and norm $(p-at_0+a^2)/\ell^4$. Its order contains $\pi$ and has discriminant congruent to $4au_0$ modulo $\ell$. By Waterhouse~\cite[Theorems~4.1, 4.2]{Waterhouse} there is an ordinary prime-field curve with endomorphism ring $\Z[A_0]$. It is locally maximal inert at $\ell$. Its large order discriminant excludes $j=0,1728$. Frobenius is scalar $\lambda$ on its $\ell$-torsion, and the congruence modulo $\ell^2$ implies rationality of every selected-root fiber over $K$ by the argument of Lemma~\ref{lem:inert-frob}. Here $\ord_\ell(p)=d$ since $d$ is odd. All lines can be marked by Tate coordinates over $K$. This supplies the asserted infinite family for a sufficiently large fixed $C_0$.

The construction also has $v_\ell(p^d-1)=1$. In that case $\pi^d\equiv1+\ell u\pmod{\ell^2}$ for a scalar unit $u$ by~\eqref{eq:inert-frob2}; the rational $\ell$-primary subgroup on either curve has order $\ell^2$ and equals its $\ell$-torsion. No nonzero marked generator has a rational $\ell$-division point. The theorem does not impose this valuation. To obtain an infinite subfamily with valuation two instead, first lift $\lambda$ to a $d$th root of unity modulo $\ell^2$, then choose a representative $a<\ell^3$ lifting it with $a^d\not\equiv1\pmod{\ell^3}$. The same CRT, trace and order construction works and gives $v_\ell(p^d-1)=2$.

\paragraph{Comparison with orbit-compatible square-root V\'elu.}
Bernstein--De Feo--Leroux--Smith~\cite[Section~4.14]{BDLS} already consider organizing the two additive index sets by Frobenius orbits for irrational generators. In our narrower infinite subfamily a direct no-repetition sum-and-difference decomposition with both nonempty sides unions of complete abscissa orbits would have
\[
 2|I||J|\ge2d^2>\ell-1,
\]
exceeding even the full set of nonzero indices (and hence the set of one representative per sign pair). This only rules out that particular complete-orbit, no-repetition decomposition. Allowing multiplicities with corrections, partial orbits, different fields or other algorithms is not ruled out. The arbitrary masks in our block construction require no additive index decomposition. The orbit/norm techniques of~\cite{FastFrob} used one orbit at a time have, under the straightforward conversion to this bit model, budget $\ell^{1+o(1)}$ for quotient and a fixed number of auxiliary images; the bound here comes from the additional compression inside each block. Computing the expanded kernel polynomial, as considered in related extension-field algorithms~\cite{CaiChenPetit}, is a different output task.

The complete-output theorem is not an unrestricted sub-square-root field-operation result, does not give an absolute bit cost below $\sqrt\ell$, and leaves the general first-descent problem, including small working fields $q=p=\ell^{O(1)}$, unresolved. Its advantage is in the explicit extension-field model with the stated input promises. Some additional boundaries and uses of the root itself are recorded in Appendix~\ref{app:inert-additional}.

\section{Implementation, timings, and checks}
\label{sec:experiments}
The public research repository, \url{https://github.com/FanShuwi/radical-isogeny-sqrt}, contains the algorithm notes, source code, benchmark data and verification material. For reproducibility, the earlier material is pinned to a fixed repository revision\footnote{\url{https://github.com/FanShuwi/radical-isogeny-sqrt/tree/6fb3f3620f38cf13ca8c7d0a096e2f1ff18987ec}. The inert-gluing checks are described in the accompanying research note dated 12 December 2026.} and its verification archive. The first-descent proof and reproduction archive, and the subsequent two-stage review, are pinned separately in~\cite{InertReport,InertReviews}. These fixed revisions, rather than the moving default branch, identify the materials used here. The timings below are recorded measurements, not a new benchmark run for this manuscript. We distinguish a complete-output timing from tests of individual algebraic identities and from the theoretical costs of HD algorithms.

\subsection{Native single-block comparison}
The native paired C++ program compares the direct odd-degree projective algorithms of Decru~\cite[Algorithms~1--2]{DecruModels} with the blocked moment algorithm of Section~\ref{sec:blocks}. Both recompute the radicand and take one root, then return the same seven field elements $(b',c',r,t,u,s,\alpha)$ (which determine the entire normalized quotient and point). Equality of the common output is checked in each repetition. The measured environment uses GCC 14.2, GMP 6.3 and FLINT 3.6.0, including the latter's precomputed subproduct-tree interface, and the timed order is alternated. Table~\ref{tab:native} gives the recorded medians in seconds over five paired runs on the 512-bit prime-field fixtures. The first three rows are the CSIDH512 fixtures; the remaining rows are the additional native fixtures in ascending degree. The full per-run records are in \texttt{measurements/pointed\_native\_measurements.jsonl}.

\begin{table}[htbp]
\centering\small
\begin{tabular}{r r r r}
\toprule
$N$ & Decru (s) & Blocked (s) & Direct/blocked\\
\midrule
199       & 0.000425 & 0.004478 & 0.095\\
373       & 0.000714 & 0.004829 & 0.148\\
587       & 0.001106 & 0.006576 & 0.168\\
\midrule
127       & 0.000278 & 0.002030 & 0.137\\
509       & 0.000879 & 0.006274 & 0.140\\
2,053     & 0.003562 & 0.014155 & 0.252\\
8,209     & 0.013235 & 0.038979 & 0.340\\
32,771    & 0.054120 & 0.100461 & 0.539\\
131,101   & 0.223469 & 0.264030 & 0.846\\
196,613   & 0.317598 & 0.335449 & 0.947\\
262,147   & 0.445032 & 0.405324 & 1.098\\
393,241   & 0.652691 & 0.554590 & 1.177\\
524,309   & 0.906657 & 0.651508 & 1.392\\
1,048,583 & 1.822801 & 1.007362 & 1.809\\
\bottomrule
\end{tabular}
\caption{Recorded same-output native medians. The ratio is the direct time divided by the blocked time; below one favors the direct formulas.}\label{tab:native}
\end{table}

The small-degree constants matter: at degree 199 the blocked implementation is over ten times slower, and all recorded additional fixtures through degree 196,613 favor direct evaluation. On these particular inputs the crossover lies between 196,613 and 262,147; at degree 1,048,583 the measured speedup is about 1.81. These are empirical observations about the given code, field and build, not a universal crossover claim. In particular, the small degrees used in many isogeny walks are not a setting where the asymptotic improvement alone predicts a practical speedup.

\subsection{Factored-degree comparison}
Table~\ref{tab:factor} compares the same Python implementation in single-block and supplied-factor modes, with three alternating repetitions on 512-bit prime-field fixtures. Both recompute the radicand, verify the supplied root, and produce the full pointed output. The root is supplied for both, so its extraction is not in these timings. The Python prototype uses packed integer multiplication for polynomials; these measurements isolate the effect of the factorization schedule, not a comparison of Python with the native direct algorithm or the theoretical field-operation model.

\begin{table}[htbp]
\centering
\begin{tabular}{lrrr}
\toprule
$N$ & One block (s) & Factored (s) & Speedup\\
\midrule
$3^{12}=531441$ & 4.246 & 0.0382 & 111.2\\
$1013\cdot1019=1032247$ & 8.602 & 0.1187 & 72.5\\
\bottomrule
\end{tabular}
\caption{Recorded composite-degree timings, with factorization and root supplied.}\label{tab:factor}
\end{table}

\subsection{Branch and reduction checks}
The main fast evaluator was compared to termwise/direct output on 991 curve/root inputs and 1,263 factor orderings. The separate extension adapter checked 424 roots outside the base field across 60 field/order pairs. The archived tests include all-branch ordinary fixtures at $N=143,1073$ in both factor orders, and a balanced-versus-Miller check at $N=2^{520}$. A separate comparison of the two implementations checks 1,236 labelled inputs and 2,471 comparisons of complete outputs. These counts refer to the respective test suites and need not be disjoint.

For Theorem~\ref{thm:finite}, the small verification package checks 152 labels, of which 88 are mixed-degree and 60 have a noncoprime original cofactor. An independent rational-map audit reconstructs 24 exact dual maps and checks their inverse action on all 1,380 rational points, along with 127 cofactor values and the 88 partial-dual identities. Twelve further tests use the actual working field $\F_{25}$ and include targets outside $\F_5$ and characteristic-primary components. A degree-14 extension used by an independent division-fiber oracle is verification expense, not part of the claimed fast preprocessing. Two separate tests verify characteristic-three normalization translations. The main factored implementation accepts prime fields of characteristic at least five; the all-characteristic coverage of the general-field theorem is algebraic rather than a statement about that implementation.

For the represented-map and ordinary-input results, Table~\ref{tab:represented} records the synthetic checks on short models $y^2=x^3+ax+b$. All generators of the specified kernels and all their rational roots are checked. There are 262 signed outputs along the odd splitting path, 36 along pure two-power chains, and 314 for which a direct V\'elu map is prepared as a supplied input. The last category includes kernels rejected by~\eqref{eq:test}. The tests compare the dual equation, both coordinates, all four Tate change coefficients and both next parameters with the direct formulas. They also compare homogeneous function ratios at multiple offsets; on the even fixtures they use different fourth preimages. For instance, over $\F_{211}$ on $y^2=x^3+x+2$, with $P=(208,82)$ of order four, the two rational roots $1,-1$ share their fourth power but have signed outputs $(169,54)$ and $(152,115)$ on the normalized short quotient $y^2=x^3+123x+91$. The recovered next Tate parameters are $(41,0)$ and $(95,0)$, respectively. This is a check of the need for~\eqref{eq:exactlabel} rather than just a fourth-power label.

\begin{table}[htbp]
\centering\small
\begin{tabular}{rrrllr}
\toprule
$p$&$N$&$G$&$(a,b)$&Quotient input&Outputs\\
\midrule
311&5&5&(18,12)&split, two lines&40\\
331&5&5&(136,201)&split, ramified&20\\
577&9&9&(135,450)&split, $\lambda=\pm3$&108\\
577&9&9&(135,450)&supplied, $\lambda=0$&54\\
541&5&5&(0,3)&supplied, inert&120\\
211&4&2&(1,2)&two-power chain&4\\
181&7&1&(1,7)&split, $C=7$&6\\
193&8&8&(1,3)&two-power chain&32\\
421&12&12&(1,68)&odd split then two-power&48\\
311&10&10&(1,17)&supplied, excess valuation&40\\
431&15&5&(1,15)&split, $C=3$&40\\
491&25&5&(1,43)&supplied, excess valuation&100\\
\midrule
\multicolumn{5}{r}{Total}&612\\
\bottomrule
\end{tabular}
\caption{Recorded represented-quotient tests on prime fields. ``Supplied'' rows use direct V\'elu for the map, not an algorithm constructing it at the bound of Theorem~\ref{thm:ordinary}.}\label{tab:represented}
\end{table}

The represented checks use explicit product surfaces for homogeneous sections, dense rational interpolation for divided endomorphisms and tiny logarithm tables. These are small algebraic substitutes for general division, splitting, theta-model conversion and field logarithms; they are not measurements of the asymptotic dimension-eight construction. Likewise the inert tests in Appendix~\ref{app:inert} check the module identities, signed restriction and line-transfer formulas using dense computations rather than timing a dimension-$16g$ splitting algorithm. Neither the residual HD split nor the general common-scalar homogeneous chain of Section~\ref{sec:represented} has been implemented and benchmarked in full. The polynomial exponents and constants of those reductions can be large.

\paragraph{Reproduction.} The native paired binary uses \path{radical_projective.cpp}, compiled with GCC's \texttt{-O3}, C++17 and the \path{COMPARE_BLOCKED} definition, linked against FLINT and GMP (including GMP C++). The original driver runs five repetitions on \path{measurements/csidh512_fixtures.txt} and \path{measurements/native512_fixtures.txt}. The factored benchmark is \path{factor_descent/benchmark_factor_cutoff.py} with \texttt{--repetitions 3}. The archive \path{finite-field-checks.zip} contains \path{reproduce.py} and a SHA-256 manifest. The represented and inert checkers are \path{check_represented.py} and \path{check_inert.py}; the instructions use Python 3.10 or later, assertions enabled, and \texttt{python-flint==0.9.0}. These identify the recorded test procedures, not a new independent execution.

\subsection{Checks of the first inert descent}\label{sec:inert-checks}
The new results of Section~\ref{sec:inert-first-descent} use a separate reproduction package, \path{repro/inert-first-descent.zip}, fixed at the revision cited in~\cite{InertReport}. Table~\ref{tab:first-inert-fixtures} records the four main fixtures and one small regression case. Three of the main curves have CM field of discriminant $-7$, the other $-8$; the algorithm assumes no particular CM discriminant. The prime-field model is reconstructed from the input Tate data, and small auxiliary torsion points are constructed rather than supplied to the first-quotient routine. The first three main fixtures check all roots of one fixed line against the direct formulas; the last main fixture also constructs a homogeneous circuit. The regression case of degree 31 is outside the narrower $3\sqrt\ell/4<d<\sqrt\ell$ interval. It is counted separately.

\begin{table}[htbp]
\centering\small
\begin{tabular}{rrrllr}
\toprule
$\ell$ & $d$ & $p$ & Auxiliary data & Effective blocks & Roots \\
\midrule
307&17&11878713234308047&$19,23$&9&307\\
419&19&41201886758042627&$19,23$&10&419\\
271&15&74218668044870329&$19,23$&7&271\\
307&17&592581002329572439&$7^3$ chain&---&307\\
31&5&1972185004631&$19,29$&3&31\\
\midrule
\multicolumn{5}{r}{Main inputs}&1304\\
\multicolumn{5}{r}{Small regression}&31\\
\bottomrule
\end{tabular}
\caption{Recorded first-descent fixtures. The $7^3$ entry is a different 307-degree curve used for a two-dimensional circuit, not a general padding strategy. Counts of effective blocks refer to the respective recorded cover, and are not runtime measurements.}\label{tab:first-inert-fixtures}
\end{table}

In the three initial main cases the reconstructed short quotient, both signed coordinates of each auxiliary image, and the complete output for 997 roots are compared with independent direct formulas. The supplementary exhaustive-line test takes $P+iQ$ and $Q$ over the full rational $\ell$-torsion and reconstructs each marked input separately. It checks $308+420+272=1000$ distinct main kernel lines, their 1,000 normalized short quotients and 4,000 signed auxiliary basis images, and separately 32 lines and 128 images at degree 31. It checks one legal root per such line, not every root on every line. The branch reference path for these small fixtures uses explicit CM maps, expanded V\'elu and dual maps, and dense divisor-function reconstruction; it is not the full general eight-dimensional algorithm. FLINT is used for modular composition, and a separate small digit-splitting interpolation check verifies the composition identity; neither is an implementation of the asymptotic multipoint algorithm of~\cite{BGGKU}.

\paragraph{The complete trace in intersecting fields.}
For the 271-degree input, $K=\F_p[z]/(z^{15}+z+24)$, and the auxiliary field $L=\F_p[u]/(u^3-3)$ can be embedded in $K$. Here the tensor algebra is of rank 15 over $L$, with three factors of relative degree five. Keeping the evaluation point fixed and adding all three trace components is essential. For the first 19-torsion point the correct constant coefficient of the horizontal image in the stored power basis is 20793643609669161. Retaining one component gives 48458400437227719, and even multiplying that component's correction by three and adding the original abscissa gives the incorrect 19091477546163072. This is an exact negative control for~\eqref{eq:inert-trace}, not a lower bound on isogeny computation. On the same input $v_{271}(q-1)=2$; all 271 source lifts of Appendix~\ref{app:inert-additional} are selected before constructing the map, and their eventual signed images agree with the direct outputs. Applying an absolute trace that moves both the kernel points and the lift instead gives incorrect coordinates for every one of these roots. These are checks of the same 271 labels, not additional distinct main outputs.

\paragraph{A special homogeneous chain.}
The second degree-307 curve is defined over the prime field with $p=592581002329572439$, and uses $K=\F_p[z]/(z^{17}-2)$ and $v_{307}(q-1)=1$. Here $307+6^2=343=7^3$. The checker obtains the two-dimensional polarized map $\left(\begin{smallmatrix}6&-\dual\phi\\\phi&6\end{smallmatrix}\right)$ on $E_0\times C$ from signed small-torsion data and a chain of three multiplier-seven quotients. It verifies full evaluation rank $784=(4\cdot7)^2$ at each layer, and recovers the invariant section spaces of dimensions $784\to112\to16$ using the two kernel generators. Terminal calibration on the three-torsion grid gives a one-dimensional solution space for the projective identification. The resulting circuit has 75,264 prime-field coefficients. It computes the two absolute labels with common scale and all 307 branches; only afterwards is the expanded V\'elu map and its dual constructed for the comparison. The divided-Frobenius sampling in this particular fixture uses its explicit degree-two CM endomorphism. All 307 signed outputs, changes of coordinates and next parameters match the direct formulas. This is a real special-dimensional implementation of the homogeneous idea, rather than just comparing final points against a formula. The constants are large, and the existence of this convenient padding is special to this fixture.

\paragraph{Reproducibility and independent checks.}
The archive contains \path{run_checks.py}, \path{audit_vectors.py}, \path{blocks.py}, \path{surface.py} and the saved vectors, circuit and expected outputs. A standard-library-only audit of the five output vectors checks the normalized long quotient, radicand, signed point, coordinate change and next Tate parameters against direct recurrences and batched evaluation of Decru's formulas. It covers 1,335 rows (1,304 main and 31 small). It is a batch verification, not an algorithm with the theorem's cost for one prescribed root.

A separate two-stage AI-assisted research review~\cite{InertReviews} first compared the literature and the matching-output baseline, then checked the general argument in the report's Sections 3--5.3, including the complete trace over intersecting fields, small-field homogeneous circuit construction, common scalar, absolute label recovery and both scalar-cost estimates. Its second-stage computational checks verified the archive's 34 manifest entries, reran the standard-library audit and matched the expected output; it independently accumulated the three trace components in the 271-degree fixture and recomputed both labels with different sections and offsets using the saved 307-degree circuit. The latter check also tested all 307 corresponding branch points. That review did not rerun the FLINT-dependent paths, reconstruct the general circuit from scratch or repeat the full sampling and collision searches. The full dimension-eight chain and the quasi-linear multivariate multipoint kernel remain unimplemented in the archive. These records support the algebraic construction and its stated theoretical cost, but are not a benchmark or an independent human proof certification. No practical crossover against the single-block algorithm is claimed for Theorem~\ref{thm:first-inert}.

\section{Relation to prior work and scope}
The underlying radical correspondence is due to Castryck--Decru--Vercauteren and Decru~\cite{CDV,DecruAll,DecruModels}. Their work already identifies the unique rational radical in the case $\gcd(N,q-1)=1$ and the connection with horizontal ideals. Decru's all-degree formulas and distribution identity are the starting point of Sections~\ref{sec:blocks} and~\ref{sec:trace}, and his composite-degree discussion does not need to be rediscovered. The interpretation of labels by a scalar lift of an isogeny fiber is also established in the geometric Tate-pairing and cubical work of Robert~\cite{RobertPair,Cubical}. Our proposed additions are the bounded-degree chord block evaluation for the complete specified output, the calibrated subgroup trace and signed jet readout with their factor-sensitive costs, and the explicit absolute-label evaluation through a homogeneous circuit and fourth division.

The quotient-only and forward-evaluation algorithms used here build on Bernstein--De Feo--Leroux--Smith~\cite{BDLS}. The general representation, dual, exact division and coprime splitting tools in Sections~\ref{sec:finite}--\ref{sec:ordinary} belong to Robert~\cite{RobertHD} and the related work on high-dimensional isogenies. In particular, Robert's Example~6.14 treats prime-order rational kernels with distinct Frobenius eigenvalues, and Page--Robert~\cite[Section~6]{Clapotis} already give a polynomial-time horizontal quotient from a rational generator and a supplied degree factorization. The shifted-Frobenius lemma is an explicit reduction using those tools: it isolates the residual composite degree without factoring it and computes the rational inverse of the dual. It is the combination with partial calibrated descent that gives the dependence on the prime support of $\gcd(N,q-1)$, rather than a new high-dimensional splitting algorithm. The ordinary test gives an explicit local criterion for the applicability of a coprime construction; it is not a priority claim for horizontal isogeny evaluation.

The extension-field first-descent algorithm uses the classical V\'elu sums and their signed forward readout, not a new radical correspondence. Bernstein--De Feo--Leroux--Smith~\cite[Section~4.14]{BDLS} already discuss Frobenius-compatible index sets. Banegas--Gilchrist--Le D\'ev\'ehat--Smith~\cite[Sections~4.7, 5]{FastFrob} exploit orbit representatives, norms and short multiplicative-index chains for rational isogeny evaluation; Cai--Chen--Petit~\cite[Section~4]{CaiChenPetit} and the preceding work on kernel-polynomial reconstruction address extension-field computations. Orbit compression, fast modular composition~\cite{KU,BGGKU}, polarized padding~\cite{RobertHD} and section descent~\cite{Mumford} are inherited tools. The additional construction here is the small-prime collision count, arbitrary-mask rational-function sum formed before extension-field substitution, and the integration of this first signed interpolation with an explicit small-field circuit and the costs of absolute label recovery. The finite-field input promises and matching output are essential to the exponent comparison; the two-stage literature/proof review~\cite{InertReviews} records a qualified comparison, not a priority certification.

Other relevant work includes radical two-power constructions and modular interpretations of radical isogenies~\cite{RadicalTwo,Pribanic}. The ascending algorithms of Galbraith--Gilchrist--Robert~\cite{Ascending} use different supplied data and retain a square-root quotient step. We do not claim an unrestricted sub-square-root algorithm for prime-degree selected-root inputs, a solution of the general repeated-eigenvalue problem, or a lower bound for arbitrary algorithms in excluded cases. The special supersingular families and other exploratory computations in the repository are outside the scope of the theorems here. The literature comparison in the accompanying \texttt{PRIOR\_ART.md} records the closest inspected works, including recent all-degree radical formulas; the proposed end-to-end selected-root bounds appear distinct from those inspected. This is a qualified comparison, not certification of priority or a claim that unpublished work cannot overlap.

\paragraph{Conclusion.}
A selected radical can be transported through normalized subquotients by retaining one exact scalar, and the final signed point can be read from local derivatives. This provides the factor-sensitive field-operation algorithm with no new root extraction. The finite-field and represented-quotient reductions give further savings when the indicated arithmetic or representation hypotheses hold. The first descent itself is accelerated by a separate bit algorithm on the ordinary inert family of Theorem~\ref{thm:first-inert}: it constructs the initial signed map and retains the original radical within the improved upper bound stated there. The general first-descent problem outside those hypotheses remains unresolved and is separate from label selection once a map is known.

\paragraph{Use of AI and verification.}
OpenAI's GPT-6.2 Astra and GPT-6.3 Astra models were used in developing the algorithms, drafting proofs, writing code and tests, and preparing this manuscript. The recorded tests are computational checks, and the separate first-descent proof review was also AI-assisted. Independent human verification and peer review are not asserted.

\appendix
\section{Inert gluings and the first descending map}
\label{app:inert}
The ordinary test fails at an inert prime in the actual maximal local order, although a valid selected root may exist for every marked line. A natural question is whether a polarized quotient of a power of the original curve could supply a missing signed elliptic map. We give a dichotomy for Lagrangian kernels killed by the inert prime. This appendix concerns constructing signed maps, not the subsequent root-label computation of Section~\ref{sec:represented}.

\subsection{Setting and dichotomy}
Let $E/k=\F_q$ be ordinary, $p>3$, and let $\ell\ge5$ be a prime different from $p$ and inert in the actual order: $\mathcal O_\ell=\End(E)\otimes\Z_\ell$ is the unramified quadratic maximal order. Inertness merely in the rational quadratic field at a prime dividing the conductor is not sufficient. Put
\[
 b=\max\{j:(2\pi_q-[t])/[\ell^j]\in\End(E)\},\quad
 \delta=(2\pi_q-[t])/[\ell^b],\quad \delta^2=[-D],\quad D=(4q-t^2)/\ell^{2b}.
\]
The primitive trace-zero element gives $\mathcal O_\ell=\Z_\ell[\delta]$, $-D$ is nonsquare modulo $\ell$, and $p\nmid D$ by ordinarity ($p\nmid t$). The endomorphism is computed by the same division procedure as in Section~\ref{sec:ordinary}. A rational point $P$ of order $\ell$ identifies $E[\ell]$ with $F=\F_\ell[\delta]\simeq\F_{\ell^2}$ via $1\mapsto P$; Frobenius is multiplication by a field element fixing 1, hence all $\ell$-torsion is rational. The rational-label criterion of Section~\ref{sec:ordinary} shows that a valid rational root exists precisely when $(\pi_q-1)/[\ell]$ is scalar modulo $\ell$ in $F$, since a nonscalar element has no invariant line. This is equivalent to $b\ge2$; in that case all lines have rational labels. For the selected-root application we assume such a valid rational root; the reductions below do not use its value.

Fix a dimension $g$ and the product polarization on $E^g$. Let $H\subset F^g$ be Lagrangian for the product Weil form, specified by a basis in these coordinates, and $Q_H:E^g\to B_H$ the polarized quotient of multiplier $\ell$ (a map of multiplier $m$ satisfies $f^\dagger f=[m]$). The output representation includes the target polarized model, degree and signed evaluation over extensions; in dimension one it is normalized short V\'elu. Higher-dimensional models use the level-four theta representation.

\begin{theorem}[Inert gluing dichotomy]\label{thm:inert}
Let $r=\dim_{\F_\ell}(H+\delta H)-g$. Then:
\begin{enumerate}
 \item The minimum $v_\ell(\deg f)$ over isogenies $f:E^g\to B_H$, without requiring polarization preservation, is $r$.
 \item If $r=0$, a representation of $Q_H$ can be constructed in expected polynomial time in $\log q$.
 \item If $r>0$, constructing a representation of $Q_H$ and constructing the normalized signed quotient by any prescribed line in $F$ (in the specified coordinates) reduce to one another in expected polynomial time in $\log q$ and the representation costs, for fixed $g$.
\end{enumerate}
The first elliptic descending map is not provided by this reduction. A general initialization from $E,P$ can use square-root V\'elu with compact representation conversion, at expected bit cost $\softO(\sqrt\ell)(\log q)^{O(1)}$. After that, $J$ requested lines in the same coordinates on the same $E,\ell$ have total map cost $(\softO(\sqrt\ell)+J)(\log q)^{O(1)}$; if generators are given only as points, coordinate conversion additionally costs two order-$\ell$ field logarithms per point. Theorem~\ref{thm:first-inert} supplies a different, improved initialization on its special extension-field family; the overhead of the present general reductions is still polynomial in $\log q$ and is not claimed to preserve that fine-grained bit bound.
\end{theorem}

\subsection{Local rank and conductor obstruction}
Use the Hermitian form $h(x,y)=\sum_i\bar x_i y_i$, with conjugation sending $\delta$ to $-\delta$. In the basis $P,\delta P$ its $\delta$ coefficient gives the Weil form up to the choice of generator of $\mu_\ell$. On $H$ its values are therefore in $\F_\ell$ and its restriction is symmetric. Its radical is $H\cap\delta H$, since for $x\in H$, orthogonality to $H$ for both coefficients is equivalent to $\delta x\in H$ by maximal isotropy. This radical is the largest $F$-subspace contained in $H$. If its $F$-dimension is $a$, then $r=g-2a=\operatorname{rank}_{\F_\ell}(h|_H)$. For example, for a surface graph $H=\{(x,\sigma x)\}$ of an anti-isometry, $r=0$ exactly when $\sigma$ commutes with $\delta$ (multiplication by a norm-$-1$ element of $F$). Other graphs and products of two lines have $r=2$.

For any variety isogenous to a power of $E$, identify its rational Tate space by an isogeny and set
\[
 I(L)=\operatorname{length}_{\Z_\ell}(\mathcal O_\ell L/L),
\]
where $L$ is its Tate lattice and $\mathcal O_\ell$ acts centrally. Transport does not depend on the choice of isogeny, since rational homomorphisms are matrices over the same commutative CM field. The target lattice of $Q_H$ is the enlargement of $L_0=T_\ell(E^g)$ in $\ell^{-1}L_0$ associated to $H$. Saturation by $\mathcal O_\ell$ replaces $H$ by $H+\delta H$, giving $I(B_H)=r$. For an isogeny with lattice inclusion $L\subset M$ of colength $s=v_\ell(\deg f)$, the module $\mathcal O_\ell M/\mathcal O_\ell L$ is generated by the two images of $M/L$ under $1,\delta$. Thus its length is at most $2s$ and
\[
 I(M)-I(L)=\operatorname{length}(\mathcal O_\ell M/\mathcal O_\ell L)-s,
 \qquad |I(M)-I(L)|\le s.
\]
Starting from $I(L_0)=0$ proves the lower bound in (1).

The same invariant shows a limitation of particular operations. Products add the indices. Subvarieties and connected quotients of zero-index varieties have index zero, by intersection and projection of the centrally stable lattices; the same holds for duals using the dual lattice and conjugation. Prime-to-$\ell$ isogenies preserve the index. Splitting a known map between zero-index objects into two isogenies of coprime degrees also keeps the intermediate object at index zero, since one leg has degree prime to $\ell$. These statements persist after extending the ground field. Thus these operations, even combined with matrix endomorphisms and product decompositions, cannot produce a positive-index target starting with zero-index objects. This is a structural obstruction to the stated operations, not a computational lower bound for every possible algorithm.

\subsection{Reduction to line and stable-plane blocks}
We use one auxiliary operation, justified in Section~\ref{app:split}: given a represented polarized map from $E^g$ of multiplier $\ell n$ with $\gcd(n,p\ell)=1$, extract the first multiplier-$\ell$ factor and its signed map. Its kernel is the part killed by $\ell$.

\paragraph{Block form and a lift.}
A unitary transformation over $F$ carries $H$ to a direct sum $H_0$ of $r$ separate coordinate lines $s_i\F_\ell$ and $a$ planes $F(1,z)$ with $z\bar z=-1$ on disjoint pairs of axes. Here is a constructive proof. While the restricted symmetric form is nonzero, choose a vector of nonzero norm (try basis vectors and pairwise sums) and send it to a coordinate vector of the same norm. Clear its coordinate from the remaining generators. A prescribed nonzero norm $c$ is obtained by sampling $y\in\F_\ell$ and solving $x^2=c-dy^2$, with success probability at least $1/2$ by the norm-fiber size $\ell+1$. The remaining radical is an $F$-space. For a nonzero isotropic $u$ choose $v$ in the ambient complement with $h(u,v)=1$, then replace $v$ by $v-h(v,v)u/2$. Now $u/2+v,u/2-v$ are orthogonal of norms $1,-1$, and can be sent to $e_i,ze_{i+1}$. This sends $u$ to $e_i+ze_{i+1}$; the orthogonal remaining generators can be cleared of both coordinates by subtracting multiples of that vector over $F$. Iterate.

The elementary unitary map sending $x$ to $y$ of the same nonzero norm is $R=1-ww^\dagger/c$, with $w=x-y$ and $c=h(w,x)\ne0$. Indeed $c+\bar c=h(w,w)$, so $R^\dagger R=1$ and $Rx=y$. If $c=0$ but $x\ne y$, go via $-y$; then both denominators are twice the common norm. Such operations can be made on the orthogonal complement of already fixed axes. To lift each of the bounded number of maps, choose $W\in\Z[\delta]^g$ with even coefficients lifting $w$, and put
\[
 C=W^\dagger W/2+y\delta,\quad M=C\bar C,\quad T_R=\bar C(C1-WW^\dagger).
\]
Choose $y\bmod\ell$ to give $C\equiv c$; the real part already agrees by the trace identity. Three consecutive choices in this progression avoid $p\mid M$ because the norm is quadratic with unit leading coefficient modulo $p$. Then $T_R^\dagger T_R=[M^2]$ and $T_R\equiv M R\pmod\ell$, with $M$ a scalar unit modulo $\ell$. The product $T$ of the lifted transformations has multiplier $n$ prime to $p\ell$, sends $H$ to $H_0$, and $T^\dagger H_0=H$. Its entries in the basis $1,\delta$ and its multiplier have $O_g(\log q)$ bits.

\paragraph{Stable plane.}
For a stable block lift $z$ to $Z\in\Z[\delta]$ and take
\[
 D=\begin{pmatrix}1&\bar Z\\-Z&1\end{pmatrix},\qquad
 D^\dagger D=[1+Z\bar Z]=[\ell m].
\]
Vary a coefficient nonzero modulo $\ell$ by $j\ell$. Exactly one residue of $j\bmod\ell$ makes $\ell\mid m$, by the nonzero derivative of the norm, and at most two residues modulo $p$ make $p\mid m$. Trying $j=0,1,2,3$ suffices. The kernel on $E[\ell]^2$ is $F(1,z)$, so the auxiliary splitting operation gives the stable block quotient in polynomial time.

\paragraph{One line supplies every line.}
Suppose a signed elliptic quotient $S:E\to A_0$ with kernel $K_0$ is given. Write any desired line as $cK_0$ using a ratio of nonzero generators in $F$. Lift $c$ to $C\in\Z[\delta]$ of norm $m$ prime to $p\ell$ (vary a coefficient as above to avoid $p$). Then $S\bar C:E\to A_0$ has degree $\ell m$, and its kernel on $E[\ell]$ is precisely $cK_0$ since $\bar C C=[m]$. Coprime splitting yields the desired first factor. Notice that the target $A_0$ of the given map already has positive index.

\paragraph{Assemble and reverse.}
Take the product $Q_0$ of the line and stable block quotients. Extract the first multiplier-$\ell$ factor of $Q_0T$ to get $Q_H$. Conversely, given $Q_H$, extract that factor of $Q_HT^\dagger$ to obtain $Q_0$. If $r>0$, decompose its polarized target and restrict to a source line axis; the single nonzero factor, identified on small prime-to-$p\ell$ torsion, gives a signed elliptic quotient. Transfer it to any prescribed line as just described. Normalization of this elliptic evaluator uses the invariant differential and the fixed-degree conversion from a level-four elliptic model to a short model; as in Section~\ref{sec:ordinary}, this fixes both the target and the sign. For the minimum degree valuation in Theorem~\ref{thm:inert}, in each stable block factor $D=\chi Q_{\rm block}$ and use $\chi^\dagger:E^2\to B_{\rm block}$ of degree $m^2$ instead of $Q_{\rm block}$. Keep the $r$ elliptic maps. This gives degree valuation $r$ to the product target of $Q_0$. The factorization of $Q_HT^\dagger$ through $Q_0$ gives a final leg of multiplier $n$ prime to $\ell$. The lower bound is attained, and the reductions establish (2) and (3), subject to the auxiliary splitting operation proved next.

\subsection{Auxiliary coprime split for polarized maps}
\label{app:split}
Here the endpoints of the known polarized map need not be equal. We use Kani's diamond and the padding method of Robert~\cite[Theorem~5.12 and Proposition~6.11]{RobertHD}; compare the higher-dimensional endomorphism construction in Page--Robert--Soumier~\cite[Lemma~5.15]{PRS}. The representation operations on fixed-dimensional principally polarized varieties use the level-four model of Corte-Real Santos--Piasecki--Wesolowski~\cite[Proposition~4.3, Lemmas~6.7 and 6.23, Theorem~6.25]{CRPW}. This dependence is essential to the reduction; in particular a point-only oracle without the indicated model-conversion and adjoint operations is not a substitute for the cited framework.

Let $G_1:A_0=E^g\to B_0$ have multiplier $\ell n$, with $n$ prime to $p\ell$, signed evaluations on extensions and target model given. Abstractly factor $G_1=u'u$ with multipliers $\ell,n$ respectively. The primary parts of its maximal isotropic kernel at the two coprime levels give these polarized factors; the intermediate $U$ is not given. Choose a squarefree product $S_0>4\ell n$ of small primes above 16 omitting those dividing $p\ell n$. Write $S_0=a\ell+bn$ with $a,b>0$: start with $1\le a\le n$ in the correct residue class, and try adding $0,n,2n$ to avoid $p\mid ab$. The lower bound on $S_0$ ensures positivity. Divide $a,b,S_0$ by $\gcd(a,b)$; the resulting $m_1=a\ell,m_2=bn$ are coprime because $S_0$ was prime to $\ell n$ and now $a,b$ are coprime. Their sum, denoted $S_0$ again, remains squarefree and smooth.

On eight copies of $A_0$ use the integer matrix
\[
 \rho=\begin{pmatrix}1_4&-D^t\\D&1_4\end{pmatrix},\qquad D^tD=(a-1)1_4,\qquad \rho^t\rho=a1_8.
\]
Here $D$ is a four-square matrix (zero when $a=1$). On eight copies of $B_0$ use $\tau$ of multiplier $b$ built from two four-square blocks. Finding four squares costs expected polynomial time~\cite{PT}. Set $G_*=\tau G_1^{\times8}\rho$. Its two orders of splitting give $G_*=u_2u_1=v_1v_2$, where $u_1=u^{\times8}\rho$ and $u_2=\tau(u')^{\times8}$, with subscripts referring to the respective multipliers $m_1,m_2$. The first intermediate variety is $U^8$; denote the other intermediate variety by $V_0$. The diamond map is
\[
 \Psi=\begin{pmatrix}u_1&u_2^\dagger\\-v_2&v_1^\dagger\end{pmatrix}:
 A_0^8\times B_0^8\longrightarrow U^8\times V_0.
\]
Multiplication of its blocks shows multiplier $S_0=m_1+m_2$. Its kernel is $\{([m_1]X,G_*X):X\in A_0^8[S_0]\}$: substitution gives zero and the subgroup has the full kernel size since $m_1$ is a unit modulo $S_0$. Hence the known signed evaluations of $G_*$ on the separate small torsion bases suffice to construct this polarized quotient by the CRT and theta algorithms, without knowing $U,V_0$.

Decompose the polarized output into indecomposable factors. Such a decomposition respects the indicated product up to permutation and polarized isomorphism. To see the uniqueness property used here, restrict the projections of a second decomposition to an indecomposable factor; their adjoint composites are integral positive semidefinite endomorphisms summing to one. Their eigenvalues, and all algebraic conjugates, lie in $[0,1]$ by Rosati positivity and integrality. Each nonzero eigenvalue therefore equals one by its algebraic norm. The resulting symmetric idempotents give orthogonal direct polarized decompositions, so indecomposability leaves only one nonzero component; it is a direct factor by the adjoint retraction.

For each output factor let $J_0$ be the row of the computed quotient restricted to $A_0^8$. Then $J_0J_0^\dagger$ equals $[m_1]$ or $[m_2]$. Distinguish by evaluating $J_0J_0^\dagger J_0$ on a basis of $A_0^8[s]$ for a small prime $s\nmid p m_1m_2(m_1-m_2)$. The rows are surjective on this torsion. For the first kind, $J_0\rho^\dagger$ is a component of $[a]u^{\times8}$ up to isomorphism. Keep those rows nonzero on the first copy of $A_0[s]$. Restrict the original rows $J_0$ to that copy. As $\rho_{11}=1$, together they give the signed map $u$ with no padding scalar remaining. This produces both its target and evaluator, not just its abstract isogeny class.

All relevant multipliers have $O_g(\log q)$ bits. The excluded primes have total logarithmic weight $O_g(\log q)$, hence the largest auxiliary prime, including the row-test prime, is $O_g(\log q)$ by the prime number theorem. The maximum dimension is $16g$. Level structure has bounded extension cost for fixed dimension, and each auxiliary $s$-torsion basis of the starting elliptic curve requires degree at most $|\operatorname{GL}_2(\F_s)|<s^4$. The CRT kernel is represented by these separate bases and their images; the primary and prefix quotients are defined over the common model field, and the conversion uses separate torsion fields and polynomial-degree composita as in~\cite[Proposition~4.3]{CRPW}. It does not require one field containing all the $S_0$-torsion. The finite-field representation algorithms, including product decomposition and adjoints, are used with these fixed-dimensional and polynomial-degree hypotheses; their costs, not just the number of calls, are polynomial. No factorization of $n$, of the padding coefficients, or of the remaining discriminant is used. A bounded number of successive splits for fixed $g$ proves the overhead asserted in Theorem~\ref{thm:inert}.

For initialization, compute a single normalized signed elliptic quotient using square-root V\'elu, and evaluate it on the small CRT bases to construct its compact representation via~\cite[Theorem~5.19 and Corollary~5.22]{RobertHD}. Its bit cost is $\softO(\sqrt\ell)(\log q)^{O(1)}$, including conversion. Reuse that first map for each line, at expected polynomial overhead per line, instead of iterating through newly obtained targets. If new points are supplied in elliptic coordinates rather than in the $F$ basis, recover their coefficients by pairing against $P,\delta P$ and taking two logarithms in the order-$\ell$ group $\mu_\ell(k)$. The Weil pairing of $P,\delta P$ generates that group. This also accounts for coordinate conversion for an explicitly given basis of $H$. The map-cost bound in Theorem~\ref{thm:inert} excludes additional root selection costs, which are precisely the separate represented-quotient costs in Theorem~\ref{thm:represented}.

\subsection{Direct signed extraction from a reflection graph}
For a surface there is a second, explicit restriction argument. Let $K,L$ be distinct lines, and $\sigma$ act by $+1$ on $K$ and $-1$ on $L$. Suppose the graph quotient $Q:E^2\to B$ is given in the complete $|4\Theta_B|$ embedding and can be evaluated on a length-15 jet at zero. This is an additional interface for this direct extraction, not a property of every point-only oracle. The diagonal and antidiagonal restrictions have kernels $K,L$, respectively. We show that the normalized signed evaluator of either can be recovered by constant-size linear algebra and one call to $Q$ per subsequent evaluation.

For the diagonal, the image $X$ is an embedded copy of $E/K$, and the principal polarization of $B$ restricts to degree two: its pullback to $E$ has degree $2\ell$ and the elliptic quotient has degree $\ell$. The restricted fourth-power line bundle is $8[O]$, since symmetry removes any discrepancy after taking fourth powers. The map on global sections is surjective. Indeed pull back $4\Theta_B-X$ by the \'etale isogeny $(U,V)\mapsto Q(U+V,U-V)$, of multiplier $2\ell$. The preimage of $X$ is $E\times[2]^{-1}L$, because $2V$ must belong to $(1-\sigma)E[\ell]=L$. The pulled-back bundle is an external product of degrees $8\ell,4\ell$. Its first cohomology vanishes by K\"unneth, and trace gives the same vanishing before pullback because the degree is prime to $p$. The restriction sequence proves surjectivity. Interchanging the diagonal and antidiagonal interchanges the two kernels.

On the short source let $w=-x/y$. Row-reduce the sixteen projective coordinate series of $Q(Z,Z)$ modulo $w^{15}$, retaining their linear combinations. A common unit series multiplying all coordinates is harmless. The pivot orders are $0,1,\ldots,6,8$ by Riemann--Roch for $8[O]$ on an elliptic curve and the \'etaleness of the restriction quotient. Take monic rows $s_5,s_6,s_8$ of the indicated orders; $s_8$ has divisor $8[O]$ on the embedded curve. From $s_6/s_8$ subtract its Laurent constant to obtain $X_1$. From $-s_5/s_8$ subtract the multiple of $X_1$ cancelling the $w^{-2}$ term, and then subtract its constant, to obtain $Y_1$. These functions are the V\'elu functions: they have the required sole poles on the embedded elliptic curve with leading terms $w^{-2},-w^{-3}$ on the source, and their differences from the V\'elu functions are in the smaller pole spaces. The normalized V\'elu corrections have zero constant at the origin, so those differences vanish. In particular the sign is fixed by the leading term.

With $U_0=w^2X_1$ and $V_1=w^3Y_1$, the normalized short coefficients $a',b'$ are read from
\[
 V_1^2-U_0^3=a'w^4U_0+b'w^6\pmod{w^7}.
\]
Here $U_0=1+O(w^4)$ by evenness and normalization. The highest necessary input jet index is $8+6=14$. The recovered linear forms and constants give the signed point on the normalized target at every projective image, returning infinity when $s_8=0$.

\subsection{Checks and limits of the inert reduction}
The inert checker first exhausts Lagrangian planes in the torsion module for primes 5, 7 and 11, checking the rank formula, integral multiplier identities, both lifts on the subspaces and every ordered transfer of lines. The counts of stable graphs, other graphs and products of lines are $(6,114,36)$, $(8,328,64)$ and $(12,1308,144)$ respectively. There are 36 additional module checks in dimensions three through six. The actual surface tests use the following short curves and compare both signed restrictions of each reflection with direct V\'elu:
\begin{center}\small
\begin{tabular}{rrrrr}
\toprule
$p$&$\ell$&Graphs&Restrictions&Signed comparisons\\
\midrule
541&5&15&30&1380\\
1708984411&5&15&30&1380\\
512127626501&7&28&56&4368\\
\bottomrule
\end{tabular}
\end{center}
The short coefficients and traces, in the same row order, are
\[\begin{array}{rrr}a&b&t\\ 0&3&17\\892033110&675148212&1262\\143583113667&110415830378&7219\end{array}\]
The last two fixtures use the inert progression of Section~\ref{sec:ordinary}. The traces are certified by points of orders exceeding $4\sqrt p$. Full rational $\ell$-torsion on each quotient is checked, as is the absence of rational division of a generator. The verification of Frobenius division uses $E[\ell^3]$ over extensions of respective degrees 25, 25 and 49; those fields are not part of the fast reduction. On these fixtures $\pi_p=1+\ell A$ with $A$ invertible modulo $\ell$, so by binomial expansion $\pi_p^j-1$ equals $\ell^{1+v_\ell(j)}$ times an invertible matrix. Thus primitive $\ell^3$ points really require degree $\ell^2$, illustrating why this verification method must not be used as preprocessing for the claimed bound.

For independence of the surface check, the graph quotient coordinates are built before elliptic V\'elu comparisons. In each factor use sections of $4\ell[O]$. For $T\in E[\ell]$, take $f_T$ of divisor $\ell[-T]-\ell[O]$, put $c_T=f_T(Z)f_T(-Z-T)$ (constant), and use the translation action $s(Z)\mapsto f_T(Z)^4s(Z+T)/c_T^2$. For $T=O$ use the identity. The full-period product has square $c_T^\ell$ by inversion, giving an action of order $\ell$. Inversion conjugates it to its inverse. On the graph the fourth-power Weil commutators cancel by anti-isometry; the remaining scalar in the group law has order dividing $\ell$ and also divides two by inversion, hence is one. This is the symmetric splitting of the translation action; any other symmetric splitting differs by a character equal to its inverse. Invariant sections thus give the level-four system on the quotient. The checker sums over the full graph, selects sixteen independent section traces and uses the same columns for the jets. It compares on $4\ell+1$ fresh points and on the entire $\ell$-torsion, including a common nonconstant unit multiplier for the jet. The difference of two degree-$\ell$ elliptic maps has degree at most $4\ell$ by the degree parallelogram law. The dense construction uses $\ell^2$ terms per trace, and supplies no fast first quotient.

In a separate experiment at $p=541$, only one signed elliptic quotient is initialized by V\'elu, and the other lines are reached using the complementary map $S\bar C$. The small checker recovers the complementary kernel by polynomial gcd, normalizes the companion and interpolates the quotient from the composition identity. It verifies all 525 rational points for each of the six lines, for 3150 signed comparisons. This is a small exact-map substitute for splitting, not a performance measurement of the general $16g$-dimensional algorithm.

Classical graph gluing, Kani's diamond and the representation/splitting algorithms are not contributions of this work. See also Page--Robert~\cite[Sections~3.4, 6--7]{Clapotis} for the conductor obstruction in class-group evaluation, and Galbraith~\cite[Sections~5, 8]{Galbraith} for the problem of obtaining a descending map. The additional statements here are the rank invariant, its exact minimum degree valuation, the two reductions with specified kernels, and the signed reflection restriction. The gluing reductions themselves do not accelerate the construction of the initial elliptic descent. Section~\ref{sec:inert-first-descent} gives a separate improvement for a restricted family over explicitly represented extension fields. The general first-descent problem remains open; no time lower bound for other constructions is implied.

\section{Further properties of the extension-field construction}
\label{app:inert-additional}
We keep the notation and hypotheses of Section~\ref{sec:inert-first-descent}. The results here are not needed for the proof of Theorem~\ref{thm:first-inert}. They clarify the information supplied by the radical and the limitations of two specific summation constructions.

\subsection{Generating an arbitrary legal root and preselecting the source lift}
Put $\nu=v_\ell(q-1)$ in this subsection and let $D_\alpha$ be the radicand of~\eqref{eq:radical}, with $N=\ell$. If $\nu=1$, set $Q_1=(q-1)/\ell$. The promise of a legal root implies $D_\alpha^{Q_1}=1$. Choose $0\le k<\ell$ with $1+kQ_1\equiv0\pmod\ell$. Then
\[
 D_\alpha^{(1+kQ_1)/\ell}
\]
is a legal root. This exponent can be evaluated without a long binary chain. Write $q=\ell^2 h+r_0$; the exponent is $kh+(1+k(r_0-1)/\ell)/\ell$, whose second term has $O(\log\ell)$ bits. More generally, for an integer $m$ of short bit length write $p^i=mH_i+R_i$, $0\le R_i<m$. Then
\[
 H_{i+j}=p^iH_j+R_jH_i+\lfloor R_iR_j/m\rfloor.
\]
Track the residues and the powers $D_\alpha^{H_i}$ along a binary chain, using fast Frobenius for the first term. With $m=\ell^2$, this gives $d\ell^{o(1)}$ expected bits to produce a root in the valuation-one case. This only constructs some root, and cannot replace a specified input label when its corresponding point is required.

There is a different route when $\nu\ge2$. The congruence~\eqref{eq:inert-frob2} gives $\pi^d\equiv[a^d]\pmod{\ell^2}$; since $a^{2d}\equiv q\equiv1\pmod{\ell^2}$ and $a^d\equiv1\pmod\ell$, we get full rational $\ell^2$-torsion on $E_0$. No such assumption about the quotient's $\ell^2$-torsion is needed. Let $a_i$ now be the representatives of $a^i\bmod\ell^2$. Using the construction of Section~\ref{sec:inert-circuit} on the integral source endomorphism $G_1=(\pi-[a])/[\ell^2]$ and the recurrence~\eqref{eq:inert-frob-rec} with denominator $\ell^2$ gives $G_d=(\pi^d-1)/[\ell^2]$. Its degree and its signed small-torsion data are obtained just as in the proof for $F_1$, with $\ell^{-2}$ modulo the auxiliary primes. Its degree is $(p-at_0+a^2)/\ell^4$, positive and prime to $p$ since $0<a<\ell^2$, $t_0\equiv2a\pmod{\ell^2}$ and $|t_0-a|<p$. As in the surjectivity proof there, $G_d$ maps rational points uniformly onto the full $E_0[\ell^2]$.

Sample $A_1,A_2$ in that torsion until $X=[\ell]A_1$ and $Y=[\ell]A_2$ form a basis of $E_0[\ell]$, tested by $e=e_\ell(X,Y)\ne1$ for the Weil pairing. Use~\eqref{eq:inert-log-cost} to obtain $e^i=e_\ell(P,Y)$ and $e^j=e_\ell(X,P)$, then set $R=[i]A_1+[j]A_2$. It satisfies $[\ell]R=P$. Choose $Q$ from $X,Y$ independent of $P$. Pairings are evaluated by shifted divisors and binary Miller chains.

For the scalar map $[m]$ define $h_{[m],R}$ by the principal divisor $D_{[m]R}-[m]^*D_R$. At regular arguments set
\[
 a(R)=\frac{h_{[\ell],R}(Z)}{h_{[\ell],R}(Z+P)x_{\rm Tate}(Z+P)}.
\]
Composition of divisors under $[\ell]=\dual\phi\circ\phi$ gives $h_{[\ell],R}\eqc h_{\phi,\phi R}(h_{\dual\phi,R}\circ\phi)$. The second factor cancels in the translation ratio, so $a(R)=\alpha_{\phi R}$ without knowing $\phi$. With $g_{X,Y}$ a Miller chord quotient of divisor $[X]+[Y]-[X+Y]-[O]$, normalized by its leading term at infinity, the recurrence
\begin{equation}\label{eq:inert-source-h}
 h_{[i+j],R}(Z)\eqc h_{[i],R}(Z)h_{[j],R}(Z)
 \frac{g_{-[i]R,-[j]R}(Z)}{g_{-R,-[j]Z}([i]Z)}
\end{equation}
starts with $h_{[1],R}=1$. Indeed, on the product of two copies of the curve the divisor of $1/g_{-R,-Y}(X)$ is $\mathrm{pr}_1^*D_R+\mathrm{pr}_2^*D_R-m^*D_R$, where $m$ is addition. This follows from the chord divisor on the first slice and, for a generic fixed $X$, from the divisor $[O]+[-R-X]-[-R]-[-X]$ on the second slice. The latter includes the vertical limit when $Y=-R$. Pull back along $([i],[j])$ and add the fixed chord divisor in the numerator to obtain~\eqref{eq:inert-source-h}. Use vertical or identity representatives in the opposite-point and identity cases. The recurrence can be evaluated at two generic arguments along the same binary chain, so its unknown constants cancel. The chart exceptions exclude only polynomially many geometric arguments in $\ell$ (the relevant scalar degrees are $O(\ell^2)$), and trials in $K$ have bounded expected cost.

The ratio $\eta=a(R+Q)/a(R)$ has order $\ell$ by the label torsor property. Solving $\eta^k=\alpha/a(R)$ gives
\[
 R_\alpha=R+[k]Q,\qquad [\ell]R_\alpha=P,\qquad \phi(R_\alpha)=P'_\alpha.
\]
All three scalar computations use~\eqref{eq:inert-log-cost}. Thus source preselection costs expected $\ell^{3/4+o(1)}$ bits; the final image is evaluated after the first signed map has been obtained. The same method, stopping with $a(R)$, supplies some legal root when none is specified. Together with the valuation-one construction it shows that, on this promised family, the quotient-only problems with and without a supplied arbitrary legal root reduce to one another at cost below the main term. It does not remove the need to retain the label for a prescribed next point.

When $v_\ell(q-1)=1$, no such rational source lift exists. In fact $\pi^d\equiv1+\ell u\pmod{\ell^2}$ with $u$ a scalar unit, and any solution of $[\ell]R=P$ has orbit length exactly $\ell$ over $K$. Explicitly representing such a point in its full extension would require $\Theta(d\ell\log p)$ bits in the dense model. The main algorithm of Section~\ref{sec:inert-label} avoids it. Even in the higher-valuation case $x(R_\alpha)$ has degree $d$ over the prime field, since any smaller Frobenius power fixing the abscissa would send $R_\alpha$ to $\pm R_\alpha$, and thus $P$ to $\pm P$. Applying the direct tensor-algebra sum~\eqref{eq:inert-trace} with $R_\alpha$ itself as the evaluation point would therefore use a rank-$d^2$ algebra over the prime field. Taking the absolute trace of a single $K$ value instead would also move the evaluation point. This explains the role of the small-torsion interpolation stage; it is not a lower bound against more compact tensor representations.

\subsection{Two restricted block-size obstructions}
The no-repetition comparison of Section~\ref{sec:inert-existence} concerns both sides of a sum-and-difference decomposition being unions of full abscissa orbits. Suppose instead that each nonzero abscissa is to occur with the same positive multiplicity $k$ in such a product, and that the two sides, consisting of $a,b$ complete abscissa orbits, are disjoint so that zero indices are avoided. Set $s=(\ell-1)/(2d)$. Counting sum-and-difference terms requires $k=2dab/s$. In the narrow family constructed using Maynard one can also impose $\gcd(s,d)=1$: if $r_i\mid s$ then $\ell\equiv1\pmod{dr_i}$, and even without primality there are $O(X/(dr_i)+1)$ such integers for each pair $r_1,r_2$. Summing over the pairs gives $O(X^{19/20}+\sqrt X)$, less than the main term in the existence proof. On this subfamily $s\mid2ab$, hence $\max(ad,bd)\ge d\sqrt{s/2}\gg\ell^{3/4}$. This is a restriction on an equal-multiplicity product, not on sums of several products or corrected products.

There are also finite counterexamples to the existence of any nonempty equal-multiplicity product of complete abscissa orbits. Lift the two index sets to sign-symmetric subsets of $\F_\ell^\times$ invariant under $\langle-1,\lambda\rangle$. Their additive convolution would be $k$ at every nonzero index and zero at zero. If a prime $r\mid d$ does not divide $s$, the multiplicity formula gives $r\mid k$. Writing $U_S(X)=\sum_{j\in S}X^j$, one would have $U_{I}U_{J}=0$ in $\F_r[X]/(X^\ell-1)$, so both cannot be coprime to $1+X+\cdots+X^{\ell-1}$. The recorded exhaustive checks, after rescaling a nonempty subset to contain 1, verify coprimality for all $2^{s-1}$ such subsets at $(\ell,d,r)=(307,17,17),(419,19,19),(271,15,5),(31,5,5)$. These examples do not rule out correction terms or partial orbits.

\begin{proposition}[Degree in a single-variable homomorphism block]\label{prop:inert-block-limit}
Let $D_0$ be an auxiliary elliptic curve and $V_0$ a point of order $\ell$. Suppose $f_i:D_0\to E_0$ are nonzero group homomorphisms with $\deg f_i<\ell/2$ and $0\ne f_i(V_0)\in H$, giving $h$ pairwise distinct point-orbit representatives (one per chosen orbit). Then the explicitly expanded rational function $\sum_i(3x(f_i V)^2+A)$ has polar divisor of degree $\Omega(h^3)$.
\end{proposition}
\begin{proof}
The endomorphism $f_i\dual f_j$ preserves $H$, because on $f_j(V_0)$ its value is $[\deg f_j]f_i(V_0)$. It acts as a scalar modulo $\ell$ by inertness in the actual order. Its discriminant is divisible by $\ell^2$, and has absolute value at most $4\deg f_i\deg f_j<\ell^2$. It is therefore zero. In the ordinary quadratic endomorphism algebra this forces a rational scalar. All the $f_i$ thus lie on one rational line in the homomorphism space. Intersect with the integral homomorphism lattice, choosing a primitive generator $\beta$; write $f_i=[k_i]\beta$.

Let $S_0$ be the distinct absolute values $|k_i|$ and $M_0$ its maximal elements under divisibility. There are at most two representatives per absolute value. At each point where $\beta V$ has exact order $m\in M_0$, only the summands for $|k_i|=m$ have a pole; their fourth-order leading terms do not cancel in characteristic greater than three. All involved maps are separable since their degrees are below $p$. The number of such points is
\[
 \deg\beta\,m^2\prod_{r\mid m,\ r\text{ prime}}(1-r^{-2})
 \ge\deg\beta\,m^2/\zeta_{\mathrm R}(2).
\]
Every $k\in S_0$ divides some $m\in M_0$, so $\sum_{k\in S_0}k^2\le\zeta_{\mathrm R}(2)\sum_{m\in M_0}m^2$. The sum of squares of $h$ distinct nonzero signed integers is $\Omega(h^3)$, proving the asserted polar-degree bound.
\end{proof}
This gives a bound of $d^{1/3}\ell^{o(1)}$ representatives for this restricted construction if the explicit rational-function degree budget is $d\ell^{o(1)}$. Lemma~\ref{lem:inert-smallprimes} attains this scale up to subpolynomial factors. Proposition~\ref{prop:inert-block-limit} does not concern multivariate representations, translated homomorphisms, evaluation directly modulo the input polynomial or general isogeny algorithms.


\begingroup
\small
\begin{thebibliography}{99}
\setlength{\itemsep}{3pt}
\bibitem{CDV} W. Castryck, T. Decru and F. Vercauteren, \emph{Radical isogenies}, ASIACRYPT 2020; Cryptology ePrint Archive, 2020/1108. \url{https://opencryptology.org/2020/1108}.
\bibitem{DecruAll} T. Decru, \emph{Getting to the right root: radical isogenies of every degree}, Cryptology ePrint Archive, 2026/2595. \url{https://opencryptology.org/2026/2595}.
\bibitem{DecruModels} T. Decru, \emph{Radical isogenies on every model}, Cryptology ePrint Archive, 2026/2661. \url{https://opencryptology.org/2026/2661}.
\bibitem{BDLS} D. J. Bernstein, L. De Feo, A. Leroux and B. Smith, \emph{Faster computation of isogenies of large prime degree}, ANTS XIV, 2020. \url{https://arxiv.org/abs/2003.10118}.
\bibitem{RobertHD} D. Robert, \emph{On the efficient representation of isogenies}, Cryptology ePrint Archive, 2024/1071. \url{https://www.math.u-bordeaux.fr/~damienrobert/pro/publications/articles/isogeny_survey.pdf}.
\bibitem{Clapotis} A. Page and D. Robert, \emph{Clapotis: Evaluating the isogeny class group action in polynomial time}. \url{https://www.math.u-bordeaux.fr/~damienrobert/pro/publications/articles/group_action.pdf}.
\bibitem{RobertPair} D. Robert, \emph{The geometric interpretation of the Tate pairing and its applications}. \url{https://www.math.u-bordeaux.fr/~damienrobert/pro/publications/articles/geometric_tate_pairing.pdf}.
\bibitem{Cubical} D. Robert, \emph{Fast pairings via biextensions and cubical arithmetic}, Cryptology ePrint Archive, 2024/517. \url{https://opencryptology.org/2024/517}.
\bibitem{BGS} A. Bostan, P. Gaudry and E. Schost, \emph{Linear recurrences with polynomial coefficients and application to integer factorization and Cartier--Manin operator}, SIAM J. Comput. 36 (2007). \url{https://specfun.inria.fr/bostan/publications/BoGaSc07.pdf}.
\bibitem{Schoof} R. Schoof, \emph{Elliptic curves over finite fields and the computation of square roots mod $p$}, Math. Comp. 44 (1985), 483--494.
\bibitem{PT} P. Pollack and E. Trevi\~no, \emph{Finding the four squares in Lagrange's theorem}, Math. Comp. 87 (2018), 2381--2394.
\bibitem{HAC} A. J. Menezes, P. C. van Oorschot and S. A. Vanstone, \emph{Handbook of Applied Cryptography}, CRC Press, 1996, Section 3.12. \url{https://cacr.uwaterloo.ca/hac/about/chap3.pdf}.
\bibitem{LP} H. W. Lenstra, Jr. and C. Pomerance, \emph{A rigorous time bound for factoring integers}, J. Amer. Math. Soc. 5 (1992), 483--516. \url{https://doi.org/10.1090/S0894-0347-1992-1137100-0}.
\bibitem{Linnik} T. Xylouris, \emph{On Linnik's constant}, 2009. \url{https://arxiv.org/abs/0906.2749}.
\bibitem{Waterhouse} W. C. Waterhouse, \emph{Abelian varieties over finite fields}, Ann. Sci. \'Ec. Norm. Sup. 2 (1969), 521--560. \url{https://www.numdam.org/item/ASENS_1969_4_2_4_521_0.pdf}.
\bibitem{Ascending} S. D. Galbraith, V. Gilchrist and D. Robert, \emph{Improved algorithms for ascending isogeny volcanoes, and applications}. \url{https://www.math.u-bordeaux.fr/~damienrobert/pro/publications/articles/climbing_volcanoes.pdf}.
\bibitem{RadicalTwo} S. Kunzweiler et al., \emph{Radical 2-isogenies and cryptographic hash functions in dimensions 1, 2 and 3}. \url{https://www.math.u-bordeaux.fr/~damienrobert/pro/publications/articles/thetaCGL.pdf}.
\bibitem{Pribanic} T. Pribani\'c, \emph{Radical isogenies and modular curves}, 2022. \url{https://arxiv.org/abs/2210.12840}.
\bibitem{PRS} A. Page, D. Robert and J. Soumier, \emph{On the conversion of module representations for higher dimensional supersingular isogenies}, Cryptology ePrint Archive, 2026/276. \url{https://opencryptology.org/2026/276}.
\bibitem{CRPW} M. Corte-Real Santos, E. Piasecki and B. Wesolowski, \emph{A computational framework for principally polarized abelian varieties and applications}, Cryptology ePrint Archive, 2026/1142. \url{https://opencryptology.org/2026/1142}.
\bibitem{Galbraith} S. D. Galbraith, \emph{Climbing and descending tall isogeny volcanos}, Cryptology ePrint Archive, 2024/924. \url{https://opencryptology.org/2024/924}.

\bibitem{FastFrob} G. Banegas, V. Gilchrist, A. Le D\'ev\'ehat and B. Smith, \emph{Fast and Frobenius: Rational Isogeny Evaluation over Finite Fields}, Cryptology ePrint Archive, 2023/995. \url{https://opencryptology.org/2023/995}.
\bibitem{CaiChenPetit} S. Cai, M. Chen and C. Petit, \emph{Faster algorithms for isogeny computations over extensions of finite fields}, Cryptology ePrint Archive, 2024/1852. \url{https://opencryptology.org/2024/1852}.
\bibitem{KU} K. S. Kedlaya and C. Umans, \emph{Fast polynomial factorization and modular composition}, SIAM J. Comput. 40 (2011), 1767--1802. \url{https://users.cms.caltech.edu/~umans/papers/KU08-final.pdf}.
\bibitem{BGGKU} V. Bhargava, S. Ghosh, Z. Guo, M. Kumar and C. Umans, \emph{Fast multivariate multipoint evaluation over all finite fields}, 2022. \url{https://arxiv.org/abs/2205.00342}.
\bibitem{Mumford} D. Mumford, \emph{On the equations defining abelian varieties. I}, Invent. Math. 1 (1966), 287--354.
\bibitem{Maynard} J. Maynard, \emph{Primes in arithmetic progressions to large moduli I: Fixed residue classes}. \url{https://arxiv.org/abs/2006.06572} (version 2).
\bibitem{InertReport} Accompanying research report, \emph{First specified inert descent for an ordinary extension-field family}, and reproduction archive, 13 December 2026, revision \texttt{d2241237aa47}. \url{https://github.com/FanShuwi/radical-isogeny-sqrt/tree/d2241237aa4766449b0e1b90017ce4b1c2b40827} (\path{inert-first-descent-report.md} and \path{repro/inert-first-descent.zip}).
\bibitem{InertReviews} Accompanying two-stage literature and proof review records, 13 December 2026, revision \texttt{d1f71fa948d9}. \url{https://github.com/FanShuwi/radical-isogeny-sqrt/tree/d1f71fa948d9376fc57404d2321da1a1ac681691/research/inert-first-descent-review}.
\end{thebibliography}
\endgroup
\end{document}